\documentclass[11pt]{amsart}

\usepackage[T1,OT1]{fontenc}
\DeclareTextCommand{\k}{OT1}[1]{{\fontencoding{T1}\selectfont\k{#1}}}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{label=\textup{(\roman*)},topsep=4pt,itemsep=2pt}
\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lord}{lord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\inval}{in}

\DeclareMathOperator{\Res}{Res}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\simQ}{\sim_{\QQ}}
\newcommand{\hh}{\mathsf{h}}
\newcommand{\frakh}{\mathfrak{h}}
\newcommand{\frakp}{\mathfrak{p}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\frako}{\mathfrak{o}}
\newcommand{\frakb}{\mathfrak{b}}

\title[K-stability of smooth Fano hypersurfaces]{K-stability of smooth Fano hypersurfaces}

\author{Xian Wu}

\email{scalarscales@gmail.com}

\date{\today}

\begin{document}

\begin{abstract}
	We prove that every smooth Fano hypersurface of degree at least three
	in complex projective space is uniformly K-stable. More precisely,
	for any smooth hypersurface $X \subset \PP^{n+1}_{\CC}$ of degree
	$3 \le d \le n+1$, we establish the strict inequality
	\[
	\delta_{\OO_X(1)}(X) > n+2-d.
	\]
	Together with the classical cases of projective spaces and smooth
	quadrics, this establishes the K-polystability of every smooth Fano
	hypersurface in complex projective space. By the
	Yau--Tian--Donaldson correspondence, every such hypersurface
	therefore admits a K\"ahler--Einstein metric.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

We work over $\CC$. All varieties are integral unless otherwise specified.

For a $\QQ$-Fano variety $X$ and an ample $\QQ$-Cartier divisor $L$ on $X$, the stability threshold (or $\delta$-invariant) is
\[
  \delta_L(X) := \inf_v \frac{A_X(v)}{S_L(v)},
\]
where $v$ runs over all divisorial valuations over $X$. We use this valuative characterization~\cite[Theorem~C]{BJ20}, whose basis-type definition in the anticanonical case goes back to Fujita and Odaka~\cite[Definition~0.2]{FO18}. By~\cite[Theorem~B]{BJ20} and~\cite[Theorem~1.6]{LXZ22}, $X$ is uniformly K-stable if and only if $\delta_{-K_X}(X) > 1$.

A central problem in K-stability asks whether every smooth Fano hypersurface in projective space of degree at least three is K-stable.

\begin{question}[{\cite[Problem~6]{XZ26}}]
\label{ques:XZ}
Is every smooth Fano hypersurface $X \subset \PP^{n+1}$ of degree $3 \le d \le n + 1$ K-stable?
\end{question}

For hypersurfaces of index one, K-stability was proved by Fujita~\cite[Corollary~1.4]{Fuj19}. Abban and Zhuang proved uniform K-stability in index two~\cite[Theorem~1.1]{AZ22}. Liu proved K-stability for smooth cubic fourfolds~\cite[Corollary~1.2(1)]{Liu22}, which implies uniform K-stability by~\cite[Theorem~1.6]{LXZ22}. In recent preprints, Pan and Wu~\cite{PW26} study smooth Fano cubics, and Liu and Xu~\cite{LX26} study quartics, quintics up to dimension $11$, and degrees $d \ge 6$ up to dimension $2d$.

We answer Question~\ref{ques:XZ} affirmatively in full generality.

\begin{theorem}
\label{thm:main}
Let $X = (F = 0) \subset \PP^{n+1}$ be any smooth hypersurface of degree $3 \le d \le n + 1$. Then
\[
  \delta_{\OO_X(1)}(X) > n + 2 - d.
\]
In particular, $X$ is uniformly K-stable.
\end{theorem}

For $d = 1$ or $d = 2$, a smooth hypersurface $X \subset \PP^{n+1}$ ($n \ge 1$) is isomorphic to $\PP^n$ or a smooth quadric hypersurface $Q^n$; both are homogeneous, hence K-polystable and admit K\"ahler--Einstein metrics (with $\delta_{-K_X}(X) = 1$, so they are not uniformly K-stable). Combining Theorem~\ref{thm:main} with the Yau--Tian--Donaldson correspondence~\cite{CDS15,Tia15} therefore resolves the K\"ahler--Einstein problem for all smooth Fano hypersurfaces in projective space.

\begin{corollary}
\label{cor:KE}
Every smooth Fano hypersurface $X \subset \PP^{n+1}$ of dimension $n \ge 1$ and degree $1 \le d \le n + 1$ is K-polystable and admits a K\"ahler--Einstein metric. Moreover, $X$ is uniformly K-stable if and only if $d \ge 3$.
\end{corollary}

Throughout, for a smooth hypersurface $X = (F = 0) \subset \PP^{n+1}$ of degree $d \ge 3$, we set
\[
  H_X := \OO_X(1), \qquad N := n + 1, \qquad q := n + 2, \qquad D := d - 1, \qquad r := N - D = n + 2 - d,
\]
so that $-K_X \sim r H_X$.

\medskip
\noindent\textbf{Idea of the proof.}
Fix the degree $d \ge 3$ and suppose that $X$ is a counterexample of least dimension $n$. Let a divisorial valuation $w$ compute $\lambda := \delta_{H_X}(X) \le r$, and set $\rho := \lambda/N$, $S_X := S_{H_X}(w)$, $Z := c_X(w)$, and $s := \dim Z$. The estimates in Sections~\ref{sec:proj}--\ref{sec:upper} give $d - 2 \le s < r/d$ except in the cubic fourfold case, where they give $\lambda = 3$ and $s \in \{2, 3\}$, and a restriction argument shows that $Z$ spans $\PP^5$. In both cases Section~\ref{sec:center} gives $w(\ell|_X) < 2 S_X$ for every nonzero linear form $\ell$.

We lift $w$ to an ambient divisorial valuation $v$ on $P := \PP^{n+1}$ at the least weight $a_*$ for which every nonzero homogeneous section of $X$ admits a lift of the same degree and value (Section~\ref{sec:lift}). Write $R_1 := H^0(P, \OO_P(1))$ and $w_{\max} := \max_{0 \neq \ell \in R_1} v(\ell)$. On the special fiber $Y = \Proj(\gr_w R^X)$, the base locus of the weight-zero linear system has codimension $c \ge 2$, which gives rank $k \ge 2$ for the commuting derivations induced on $\gr_v R$; for $d \ge 7$ we also exclude rank two (Section~\ref{sec:rank}). The first $k$ normalized Smith exponents of the logarithmic Jacobian of $v$ satisfy $b_j \ge a_* - w_{\max}$ (Proposition~\ref{prop:derivation-rank}). Taking $l = 3$ if $3 \le d \le 6$ and $l = 4$ if $d \ge 7$, we obtain $k \ge l - 1$ (Proposition~\ref{prop:rank-lower}) and, via the multipoint determinant inequality of Section~\ref{sec:det} (Theorem~\ref{thm:det-asymp}),
\[
  (\frakh_l - 1)(a_* - w_{\max})
  \le A_P(v) - q S_P(v)
  \le \frac{d - 1}{d}(a_* - d S_X),
  \qquad \frakh_l := \sum_{i=1}^l \frac{1}{i}.
\]
Since $\frakh_l - 1 \ge (d - 1)/d$ (with equality at $d = 6$) and $w_{\max} < d S_X \le a_*$, these bounds are incompatible (Section~\ref{sec:proof}).

The proof is self-contained with respect to all geometric estimates; Section~\ref{sec:prelim} collects the common inputs. It uses no previously established K-stability theorem for hypersurfaces of a specified degree and dimension; in particular, we recover Liu's K-stability result for smooth cubic fourfolds~\cite[Corollary~1.2(1)]{Liu22} within the general argument.

\medskip
\noindent\textbf{Acknowledgements.}
The initial draft of this manuscript was generated with ChatGPT-6.3 Astra, and subsequently revised and polished with assistance from Google Gemini 4 Neon. The author plans to conduct a thorough, line-by-line human verification of all mathematical arguments, calculations, and references.

At the time of submission, this human verification has not yet been completed. Accordingly, the results and proofs presented herein should be regarded as provisional and unverified, and are shared for open scrutiny. A revised version incorporating any necessary corrections and clarifications will be posted once the review is complete.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Stability thresholds and finite generation}
\label{subsec:conventions}

A divisorial valuation over a normal variety $T$ is a positive rational multiple of $\ord_E$ for a prime divisor $E$ on a birational model over $T$. For an ample $\QQ$-Cartier divisor $L$ on a normal projective variety $T$, put $V_m := H^0(T, mL)$ when $mL$ is Cartier, and let $v(g)$ denote the value of the zero divisor of $0 \neq g \in V_m$. Set
\[
  S_{m,L}(v) := \frac{1}{m \dim V_m} \max_{\mathcal{B}} \sum_{g \in \mathcal{B}} v(g), \quad
  S_L(v) := \lim_{m \to \infty} S_{m,L}(v), \quad
  \delta_L(T, \Delta) := \inf_v \frac{A_T(v) - v(\Delta)}{S_L(v)}
\]
for a klt pair $(T, \Delta)$ on a $\QQ$-Gorenstein variety with $\Delta \ge 0$, where $\mathcal{B}$ runs over bases of $V_m$ and the limit runs over divisible degrees. The maximum is attained by any $v$-adapted basis, and any two filtrations on a finite-dimensional vector space admit a common adapted basis.

Write $\FF_v^\beta V_m := \{g \in V_m \mid v(g) \ge \beta\}$ and $\FF_v^{>\beta} V_m := \{g \in V_m \mid v(g) > \beta\}$. For a graded ring $R_\bullet$, $\gr_v R_\bullet$ has bidegree $(m, \beta)$ component $\FF_v^\beta R_m / \FF_v^{>\beta} R_m$ (ordinary degree first), and $\inval_v g$ denotes the class of $g$ in weight $v(g)$. For a nonzero degree-one section $h$, $v(g) = v(g/h^m) + m v(h)$ in degree $m$. When $L$ is an integral $\QQ$-Cartier Weil divisor, $H^0(T, mL) := H^0(T, \OO_T(mL))$ uses reflexive divisorial sheaves, and zero-divisor values are computed via Cartier multiples.

\begin{theorem}
\label{thm:inputs}
Let $(T, \Delta)$ be a projective klt pair of dimension $n$ with an ample $\QQ$-Cartier divisor $L$.
\begin{enumerate}
  \item \textup{(\cite[Corollary~3.9, Theorem~4.4, and Theorem~B]{BJ20})} When $\Delta = 0$, the basis-type thresholds in degree $m$ converge to $\delta_L(T)$. For $v = \ord_E$ on $\pi \colon T' \to T$, $S_L(v) = L^{-n} \int_0^\infty \vol(\pi^* L - tE)\,\mathrm{d}t$. In particular, $\delta_L$ scales inversely with $L$, and if $T$ is $\QQ$-Fano then $\delta_{-K_T}(T) > 1$ implies uniform K-stability.
  \item \textup{(\cite[Theorems~1.1 and~1.2]{LXZ22})} If $(T, \Delta)$ is log Fano with $-(K_T + \Delta) \simQ \nu L$ \textup{(}$\nu > 0$\textup{)} and $\delta_L(T, \Delta)/\nu < (n + 1)/n$, then there is a divisorial minimizer $v$ computing $\delta_L(T, \Delta)$, and every such minimizer has finitely generated associated graded section ring for a sufficiently divisible Cartier multiple of $-(K_T + \Delta)$. When $L$ is very ample Cartier, $\gr_v \bigoplus_{m \ge 0} H^0(T, mL)$ is also finitely generated \textup{(}being integral over a finitely generated Veronese subring inside a finite extension of its fraction field\textup{)}.
  \item \textup{(\cite[Theorems~4.5 and~4.7]{BLZ22})} When $T$ is $\QQ$-Fano \textup{(}$\Delta = 0$\textup{)} and $\delta_{-K_T}(T) \le 1$, any finitely generated divisorial minimizer induces a special test configuration with klt Fano central fiber $Y'$ satisfying $\delta_{-K_{Y'}}(Y') = \delta_{-K_T}(T)$.
\end{enumerate}
\end{theorem}

\subsection{A local restriction lemma}
\label{subsec:restriction}

Following~\cite[Section~3]{AZ22}, let $T_\bullet$ be a finitely generated positively graded domain with $T_0 = \CC$ and $h_m := \dim T_m \sim C m^b$ ($C > 0$, $b \ge 1$). Work near the generic point of an irreducible subvariety $Z \subset \Proj T_\bullet$ (possibly a closed point) where $\Proj T_\bullet$ is smooth and a degree-one element trivializes the grading. For a basis $\mathcal{B}$ of $T_m$, set $D_m(\mathcal{B}) := \frac{1}{m h_m} \sum_{g \in \mathcal{B}} \Div(g)$. Call $a > 0$ an \emph{asymptotic lower bound} at the generic point of $Z$ if for every $0 < t < a$ there exists $m_0$ (independent of $\mathcal{B}$) such that $(\Proj T_\bullet, t D_m(\mathcal{B}))$ is log canonical near the generic point of $Z$ for all $m \ge m_0$ and all bases $\mathcal{B}$ of $T_m$.

\begin{lemma}
\label{lem:restrict}
Assume $b \ge 2$. Let $f \in T_e$ cut out a smooth divisor $F_0 = (f = 0)$ containing $Z$ near its generic point, and assume $U_\bullet := T_\bullet/(f)$ is a domain with positive leading Hilbert asymptotic. If $U_\bullet$ has asymptotic lower bound $a$ at the generic point of $Z$, then $T_\bullet$ has asymptotic lower bound $\min\{e(b + 1), (b + 1)a/b\}$. Moreover, if $0 < \tau \le 1$ satisfies $b\tau \le a$, then every divisorial valuation $v$ whose center contains $Z$ satisfies
\begin{equation}
\label{eq:restrict-excess}
  A(v) \ge (b + 1)\tau S_{T_\bullet}(v) + \bigl(1 - \tau/e\bigr) v(f),
\end{equation}
where $S_{T_\bullet}(v) := \limsup_{m \to \infty} S_{m, T_\bullet}(v)$.
\end{lemma}

\begin{proof}
For a testing valuation $v$ with center containing $Z$, replace any basis of $T_m$ by one adapted to $v$ and the powers of $f$, increasing its value on $v$. Write $D_m = c_m F_0 + R'_m$ with $R'_m \ge 0$ having no local $F_0$-component. Dividing the layer of $f$-order $j$ by $f^j$ and restricting gives a basis $\mathcal{B}_{m-je}$ of $U_{m-je}$, so
\[
  c_m = \frac{\sum_{j \ge 1} h_{m-je}}{m h_m} \longrightarrow \frac{1}{e(b + 1)}, \qquad
  R'_m|_{F_0} = \sum_{k = m - je > 0} \mu_{m,k} D_k^U(\mathcal{B}_k), \qquad
  \mu_{m,k} := \frac{k \dim U_k}{m h_m},
\]
with $h_k = 0$ for $k < 0$, and $\sum_k \mu_{m,k} = 1 - e c_m \to b/(b + 1)$.

Fix $0 < t < (b + 1)a/b$ and $a'$ with $tb/(b + 1) < a' < a$. For $k \ge k_0$, $a' D_k^U$ is uniformly log canonical at the generic point of $Z$. Choosing one closed point $p \in Z$ in the smooth locus of $F_0$, finite dimensionality bounds the multiplicity at $p$ of all nonzero sections in $\bigcup_{0 < k < k_0} U_k$ by some $L \ge 1$. On a smooth germ, multiplicity at most $L$ implies $\lct \ge \epsilon_0 := 1/L$ (by repeated inversion of adjunction~\cite{Kaw07}), so $\epsilon_0 D_k^U$ ($0 < k < k_0$) is log canonical at $p$ and hence at the generic point of $Z$. Since $\sum_{0 < k < k_0} \mu_{m,k} \to 0$,
\[
  \frac{t}{a'} \sum_{k \ge k_0} \mu_{m,k} + \frac{t}{\epsilon_0} \sum_{0 < k < k_0} \mu_{m,k} \longrightarrow \frac{tb}{a'(b + 1)} < 1.
\]
Hence $t R'_m|_{F_0}$ is a convex combination of log canonical boundaries and zero for all $m \ge m_0$ (uniformly in $\mathcal{B}$ and $v$). By inversion of adjunction~\cite{Kaw07}, $F_0 + t R'_m = t D_m + (1 - t c_m) F_0$ is log canonical near the generic point of $Z$. If $t < e(b + 1)$, then $t c_m < 1$ for $m \gg 0$, proving the first assertion. For $t < (b + 1)\tau$, testing against $v$ gives $A(v) \ge t S_{m, T_\bullet}(v) + (1 - t c_m) v(f)$; taking $\limsup_m$ and letting $t \uparrow (b + 1)\tau$ yields~\eqref{eq:restrict-excess}.
\end{proof}

\begin{lemma}
\label{lem:finite-birat}
If $T_\bullet \subset T'_\bullet$ is a finite birational graded extension inducing an isomorphism near the generic point of $Z$ with $\dim T'_m / \dim T_m \to 1$, then any asymptotic lower bound for $T'_\bullet$ at the generic point of $Z$ holds for $T_\bullet$.
\end{lemma}

\begin{proof}
Extending any basis of $T_m$ to $T'_m$ adds only effective divisors on the open set, so $D_m(\mathcal{B}) \le (\dim T'_m / \dim T_m) D'_m(\mathcal{B}')$.
\end{proof}

\subsection{Logarithmic differentials and Gauss extensions}
\label{subsec:log-diff}

Let $M$ be a function field over $\CC$, $\mu$ a divisorial valuation on $M$, $t$ a uniformizer, and $u_1, \dots, u_{\dim M - 1}$ lifts of a transcendence basis of $\kappa(\mu)/\CC$ ($\dim M := \trdeg_{\CC} M$). At the generic point of the divisor on a smooth model, $\mathrm{d}\log t, \mathrm{d}u_1, \dots, \mathrm{d}u_{\dim M - 1}$ form a basis of the lattice of logarithmic one-forms. Define $\lord_\mu(\eta)$ of a form $\eta$ as the minimum $\mu$-value of its coefficients in the exterior powers of this basis; it is invariant under invertible changes over $\OO_\mu$, and $\lord_\mu(\mathrm{d}g) \ge \mu(g)$ for $g \neq 0$. For a nonzero rational top form $\omega$ on a normal $\QQ$-Gorenstein model $T$ with function field $M$,
\begin{equation}
\label{eq:log-discrep-lord}
  A_T(\mu) = \lord_\mu(\omega) - \mu(\Div_T \omega).
\end{equation}

\begin{lemma}
\label{lem:lord-restrict}
Let $E \subset M$ be function fields over $\CC$, and suppose $\nu := \mu|_E$ is nontrivial. Then $\nu$ is divisorial, and for every nonzero top form $\theta$ of $E$, $\lord_\mu(\theta) = \lord_\nu(\theta)$ in the restricted value scale. In particular, for a wedge of $\dim E$ differentials of $E$, this order equals the minimum $\mu$-value of the maximal minors of their coefficient matrix over $M$.
\end{lemma}

\begin{proof}
Lifts of elements residually algebraically independent over $\kappa(\nu)$ are algebraically independent over $E$, so $\trdeg_{\kappa(\nu)} \kappa(\mu) \le \trdeg_E M$, hence $\trdeg_{\CC} \kappa(\nu) = \dim E - 1$ (since $\nu$ is nontrivial and discrete). Choosing a uniformizer $\pi$ of $\nu$ and lifts $b_i$ of a transcendence basis of $\kappa(\nu)/\CC$, normalization in the finite extension $E/\CC(b_i)(\pi)$ realizes $\nu$ in codimension one, so $\nu$ is divisorial.

Write $\pi = t^e U$ ($U \in \OO_\mu^\times$, $e > 0$). Modulo $t$, $\mathrm{d}\log\pi = e\,\mathrm{d}\log t + \mathrm{d}U/U$ has normal coefficient $e \neq 0$, while each $\mathrm{d}b_i$ reduces tangentially to $\mathrm{d}\bar{b}_i \in \Omega^1_{\kappa(\mu)/\CC}$, which are independent by separability. Hence $\mathrm{d}\log\pi \wedge \bigwedge_i \mathrm{d}b_i$ has integral coefficients and a unit coefficient (along $\mathrm{d}\log t \wedge \bigwedge_i \mathrm{d}\bar{b}_i$). Multiplying by the scalar of $\theta$ adds $\nu(\theta)$, and exterior expansion yields the minors statement.
\end{proof}

Normalizing $\mu(t) = 1$, for an indeterminate $y$ of rational weight $\sigma = p/b \ge 0$ in lowest terms ($b = 1$ if $\sigma = 0$), the Gauss valuation on $M(y)$ sending $\sum g_j y^j \mapsto \min_j\{\mu(g_j) + j\sigma\}$ is divisorial with value group $\frac{1}{b}\ZZ$ and transcendental residue $y^b/t^p$. Choosing $b\alpha + p\beta = 1$ gives a uniformizer $t^\alpha y^\beta$; unimodularity of the exponent matrix of $(t^\alpha y^\beta, y^b/t^p)$ shows that $\mathrm{d}\log t, \mathrm{d}\log y$ together with the residue differentials of $\mu$ form a logarithmic basis. In weight zero, homogeneous extension from a projective chart appends an independent radial unit without changing the log discrepancy of the affine coordinate top form.

\section{A multipoint determinant on projective space}
\label{sec:det}

Let $R := \CC[x_1, \dots, x_q]$ and $P := \PP^{q-1}$ ($q \ge 2$). Take $v$ to be the order along a prime divisor over $P$, extended homogeneously to the affine cone (taking the minimum across degrees). Choose $v$-adapted linear coordinates $x_1, \dots, x_q$ with weights
\[
  w_i := v(x_i), \qquad 0 = w_1 \le w_2 \le \dots \le w_q.
\]
On $x_1 \neq 0$, write $x_i = h X_i$ with $h := x_1$, $X_1 = 1$. At the generic point of the divisor, choose a uniformizer $t$ and lifts $u_2, \dots, u_{q-1}$ of a transcendence basis of $K := \kappa(v)/\CC$, expanding $X_i \in K[[t]]$ via a coefficient field containing $u_2, \dots, u_{q-1}$. Let $J$ be the $q \times q$ matrix whose $i$-th row consists of the coefficients of $\mathrm{d}x_i$ in $\mathrm{d}t/t, \mathrm{d}u_2, \dots, \mathrm{d}u_{q-1}, \mathrm{d}h/h$. Its last column is $x = (x_1, \dots, x_q)^{\mathsf{T}}$, and
\begin{equation}
\label{eq:J0}
  \ord_t \det J = A_P(v), \qquad J_0 := \diag(t^{-w_1}, \dots, t^{-w_q}) J \in \Mat_q\bigl(K(h)[[t]]\bigr).
\end{equation}
Write the Smith exponents of $J_0$ over $K(h)[[t]]$ in descending order:
\[
  b_1 \ge b_2 \ge \dots \ge b_{q-1} \ge b_q = 0, \qquad A_P(v) = \sum_{i=1}^q w_i + \sum_{i=1}^q b_i,
\]
where $b_q = 0$ since the radial column has unit entry $h$. For rational multiples of $v$, all $w_i$ and $b_i$ scale linearly. Another adapted coordinate system $x' = Cx$ with the same ordered weights satisfies $C_{ij} = 0$ for $w_j < w_i$, so $\diag(t^{-w_i}) C \diag(t^{w_j})$ is integral with unit determinant; hence the $b_i$ are independent of all choices.

\begin{theorem}
\label{thm:det-finite}
For $2 \le l \le q$ and $m \ge 1$, put $M_m := \dim R_m = \binom{m + q - 1}{q - 1}$ and $\frakh_{l,m} := \frac{q}{m M_m} \sum_{|\alpha| = m} \max_{i \le l} \alpha_i$. Then
\begin{equation}
\label{eq:det-finite}
  A_P(v) - q S_{m, \OO_P(1)}(v) \ge \frac{\frakh_{l,m} - 1}{l - 1} \sum_{j=1}^{l-1} b_j.
\end{equation}
\end{theorem}

\begin{theorem}
\label{thm:det-asymp}
For $2 \le l \le q$ and $\frakh_l := \sum_{i=1}^l 1/i$,
\begin{equation}
\label{eq:det-asymp}
  A_P(v) - q S_{\OO_P(1)}(v) \ge \frac{\frakh_l - 1}{l - 1} \sum_{j=1}^{l-1} b_j.
\end{equation}
\end{theorem}

Every argument in this section works over any algebraically closed field of characteristic zero.

Let $K_*$ be the fraction field of the tensor product over $\CC$ of $l$ copies of $K(h, c)$ (with a transcendental unit $c$). Substitute $t_i = c_i t$ into copy $i$ and work over $O := K_*[[t]]$. With $x^{(i)}$ the resulting coordinate vectors, set $T := \diag(t^{-w_1}, \dots, t^{-w_q})$ and $y^{(i)} := T x^{(i)} \in O^q$.

The entries of $\bar{y}^{(i)} \in K_*^q$ are $\CC$-linearly independent: $c_i^{w_j}$ separates distinct weights, while equal-weight leading coefficients are independent by adaptedness. By the tensor product construction, they remain linearly independent over the compositum of the remaining copies; thus no nonzero linear functional defined over earlier copies vanishes on $\bar{y}^{(i)}$, and inductively $\bar{y}^{(1)}, \dots, \bar{y}^{(l)}$ are $K_*$-linearly independent. Complete $y^{(1)}, \dots, y^{(l)}$ to a basis of $O^q$ with dual coordinates $Z_1, \dots, Z_q$ ($Z(y^{(i)}) = e_i$).

In copy $i$, make the formal substitution $t_i \mapsto c_i t(1 + \xi_1)$, $u_j^{(i)} \mapsto u_j^{(i)} + \xi_j$ ($2 \le j \le q - 1$), fixing $h_i$, and denote the perturbed coordinates by $x^{(i)}(\xi)$. For every $g \in R_m$, all $\xi$-coefficients of $g(x^{(i)}(\xi))$ have $t$-order at least $v(g)$, and this persists under any substitution $\xi \mapsto M\xi$ ($M \in \GL_{q-1}(O)$). Throughout, $Z$ and $T$ stay fixed.

For each $i$, let $M_i$ be the $(q - 1) \times (q - 1)$ matrix of linear terms in $\xi$ of $Z_a(T x^{(i)}(\xi))$ ($a \neq i$). Restoring the radial column gives $Z T J^{(i)}$ (equivalent over $O$ to $J_0$) with last column $e_i$; clearing row $i$ shows that $M_i$ has Smith exponents $b_1, \dots, b_{q-1}$. Perform a Smith decomposition of the linear-term map $O_i^{q-1} \to O_i^q / O_i y^{(i)}$ over the ring $O_i$ of copy $i$ alone, and let $B_i \subset K_*^q / K_* \bar{y}^{(i)}$ be the $(q - l)$-dimensional span of the reductions of the last $q - l$ columns of the left factor. Adding the other $l - 1$ points $\bar{y}^{(a)}$ ($a \le l$, $a \neq i$) one by one, independence over earlier copies shows that they project to a basis of $(K_*^q / K_* \bar{y}^{(i)}) / B_i$. Since $Z_a$ ($a > l$) annihilate precisely their span, they give coordinates on $B_i$. Thus in $M_i = U_i B_* V_i$ ($B_* := \diag(t^{b_1}, \dots, t^{b_{q-1}})$), the bottom-right $(q - l) \times (q - l)$ block of $U_i$ (rows $a > l$, columns $j \ge l$) is invertible modulo $t$ for every $i$ simultaneously.

Substitute $\xi = V_i^{-1}\xi'$ and rename $\xi' \to \xi$. Permuting rows only within $\{a \le l \mid a \neq i\}$ and $\{a > l\}$, and right-multiplying $U_i$ by a lower triangular $L \in \GL_{q-1}(O)$ (pivoting from column $q - 1$ down to $l$ inside $\{a > l\}$, then $l - 1$ down to $1$ inside $\{a \le l \mid a \neq i\}$), makes $U_i L \bmod t$ upper triangular. Since $B_*^{-1} L B_*$ has $(p, j)$-entry $L_{pj} t^{b_j - b_p}$ (nonzero only for $p \ge j$, where $b_j \ge b_p$), substituting $\xi = (B_*^{-1} L B_*)\xi'$ lies in $\GL_{q-1}(O)$ and replaces $U_i$ by $U_i L$. Denote the resulting fixed row order by $a_i(1), \dots, a_i(q - 1)$, with $\{a_i(1), \dots, a_i(l - 1)\} = \{a \le l \mid a \neq i\}$ and $\{a_i(l), \dots, a_i(q - 1)\} = \{a > l\}$.

\begin{lemma}
\label{lem:triang-sub}
Let $U$ be an invertible upper triangular $(q - 1) \times (q - 1)$ matrix over a field. For any subset $I$ of multi-indices of fixed degree $j$ in $q - 1$ variables, $\det\bigl([\xi^\beta](U\xi)^\alpha\bigr)_{\beta, \alpha \in I} = \prod_{\alpha \in I} \prod_p U_{pp}^{\alpha_p}$.
\end{lemma}

\begin{proof}
Order $I$ in decreasing lexicographic order. In $(U\xi)^\alpha$, any off-diagonal choice replaces some $\xi_p$ by $\xi_h$ ($h > p$), strictly decreasing the exponent at the smallest such $p$. Hence the matrix is triangular on every subset $I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det-finite}]
Form an $M_m \times M_m$ matrix over $O$ with columns a $v$-adapted basis of $R_m$ (total weight $W_m := m M_m S_{m, \OO_P(1)}(v)$). For each $|\alpha| = m$, set
\[
  i = i(\alpha) := \min\Bigl\{a \le l \;\Big|\; \alpha_a = \max_{h \le l} \alpha_h\Bigr\}, \qquad j := m - \alpha_i,
\]
and take the row $[\xi^\beta]$ at point $i$ with $\beta_p := \alpha_{a_i(p)}$ ($1 \le p < q$). These $M_m$ rows are distinct, and the determinant has $t$-order at least $W_m$. Order rows and columns in blocks by $(j, i)$ lexicographically.

Change columns over $K_*((t))$ to the polynomials $Z(Tx)^\alpha$ ($|\alpha| = m$); this shifts the determinant $t$-order by $-(m M_m/q)\sum_r w_r$. At point $i$, $Z_i(T x^{(i)}(\xi)) = 1 + O(\xi)$ and $Z_a(T x^{(i)}(\xi)) = O(\xi)$ ($a \neq i$), so column $\alpha'$ has $\xi$-order at least $m - \alpha'_i$, which is at least $j'$ and strictly greater than $j$ whenever $j = j'$ and $i < i(\alpha')$. The matrix is thus block lower triangular. In block $(j, i)$ (with row set $I_{j,i}$), column $\beta'$ contributes $(U_i B_* \xi)^{\beta'}$, so writing $\tilde{\xi} = B_* \xi$ expresses the diagonal block as
\[
  \diag_{\beta \in I_{j,i}}\Bigl(t^{\sum_{p<q} b_p \beta_p}\Bigr) \cdot \Bigl([\xi^\beta](U_i \xi)^{\beta'}\Bigr)_{\beta, \beta' \in I_{j,i}}.
\]
By Lemma~\ref{lem:triang-sub}, the second factor is invertible modulo $t$, so the block determinant has exact $t$-order $\sum_{\beta \in I_{j,i}} \sum_{p < q} b_p \beta_p$. Summing over all blocks yields
\begin{equation}
\label{eq:det-sum}
  W_m \le \frac{m M_m}{q} \sum_{r=1}^q w_r + \sum_{|\alpha| = m} \sum_{p=1}^{q-1} b_p \alpha_{a_{i(\alpha)}(p)}.
\end{equation}
Averaging~\eqref{eq:det-sum} over all $l!$ tie-breaking orders on $\{1, \dots, l\}$ (with $a_i$ fixed) chooses $i(\alpha)$ uniformly among maximizing indices for a uniform $\alpha$ of degree $m$. Conditional on $i$, the other $l - 1$ coordinates among $\{1, \dots, l\}$ are exchangeable with expected sum $\frac{m}{q}(l - \frakh_{l,m})$, while each coordinate $> l$ has unconditional mean $m/q$. Dividing by $m M_m / q$ gives
\[
  q S_{m, \OO_P(1)}(v) \le \sum_{r=1}^q w_r + \frac{l - \frakh_{l,m}}{l - 1} \sum_{p=1}^{l-1} b_p + \sum_{p=l}^{q-1} b_p,
\]
and subtracting from $A_P(v) = \sum_r w_r + \sum_{p < q} b_p$ yields~\eqref{eq:det-finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det-asymp}]
As $m \to \infty$, $\alpha/m$ converges weakly to the uniform distribution on the $(q - 1)$-simplex, where the probability that $k$ specified coordinates exceed $z \ge 0$ is $(1 - kz)_+^{q-1}$ (integral $1/(kq)$). By inclusion--exclusion,
\[
  \lim_{m \to \infty} \frakh_{l,m} = \sum_{k=1}^l (-1)^{k+1} \binom{l}{k} \frac{1}{k} = \int_0^1 \frac{1 - (1 - x)^l}{x}\,\mathrm{d}x = \frakh_l.
\]
Letting $m \to \infty$ in Theorem~\ref{thm:det-finite} gives~\eqref{eq:det-asymp}.
\end{proof}

\begin{remark}
\label{rem:det-remarks}
In fact $\frakh_{l,m} \ge \frakh_l$ for all $m \ge 1$ (by convexity of the maximum under multinomial sampling from a uniform simplex point). In particular, $\frakh_{l,m} \ge 1$ yields $q S_{m, \OO_P(1)}(v) \le A_P(v)$ in every degree $m \ge 1$, hence $\delta_{\OO_P(1)}(P) = q$. For $q \ge 3$ and $v$ the order along a smooth quadric, equality holds in~\eqref{eq:det-finite} for $l = 2$ in every degree, since $W_m = \sum_{j \ge 1} M_{m-2j} = \sum_{|\alpha|=m} \min(\alpha_1, \alpha_2)$ (with negative-index terms taken to be zero).
\end{remark}

\begin{corollary}
\label{cor:smith-lower}
If $V_a := t^a J^{-1}$ is integral and $\rk(V_a \bmod t) \ge k$, then $b_j \ge a - w_{q - k + j} \ge a - w_q$ for $1 \le j \le k$ \textup{(}in the units of $v$\textup{)}.
\end{corollary}

\begin{proof}
In the integer normalization, pick $k$ columns $i_1 < \dots < i_k$ of $V_a$ independent modulo $t$. For $p \le j$, $J_0 V_a e_{i_p} = t^{a - w_{i_p}} e_{i_p} \in t^{a - w_{i_j}} O^q$. In Smith coordinates, any entry at an exponent $< a - w_{i_j}$ is divisible by $t$, so at least $j$ exponents are $\ge a - w_{i_j}$; hence $b_j \ge a - w_{i_j} \ge a - w_{q - k + j}$.
\end{proof}

\section{Projection estimates for minimizers}
\label{sec:proj}

\begin{proposition}
\label{prop:proj}
Let $X = (F = 0) \subset \PP^{n+1}$ be a smooth hypersurface of degree $3 \le d \le n + 1$, and let a divisorial valuation $w$ compute $\theta := \delta_{H_X}(X, \Delta)$ for a klt pair $(X, \Delta)$, with $B := \gr_w \bigoplus_{m \ge 0} H^0(X, mH_X)$ finitely generated. Consider either case:
\begin{enumerate}
  \item $c_X(w) = \{p\}$ is a closed point, and $\pi \colon X \to \PP^n$ is a linear projection \'etale at $p$ with $\Delta = \sum b_\alpha \pi^* L_\alpha$ for hyperplanes $L_\alpha \subset \PP^n$ and $b_\alpha \in \QQ_{>0}$ \textup{(}empty sum allowed\textup{)}. Put $\beta := \sum b_\alpha$.
  \item $c_X(w) = Z$ is a line, $\Delta = 0$, $\theta \le r$, and $(\partial_e F)|_Z = x_0^D$ for some constant direction $e$ and nonzero linear form $x_0|_Z$. Put $\beta := r - \theta$.
\end{enumerate}
Then
\begin{equation}
\label{eq:proj-est}
  n \le \theta \frac{n + D}{N} + \beta.
\end{equation}
In particular, when $\Delta = 0$ and $\theta \le r$, both cases are impossible, since $\theta\frac{n + D}{N} + (r - \theta) \le r\frac{n + D}{N} = n - \frac{D(D - 1)}{N} < n$.
\end{proposition}

\subsection{The Rees algebra and first variation on the special fiber}
\label{subsec:rees}

Write $R_m^X := H^0(X, mH_X)$, $b_m := \dim R_m^X$, and normalize $w$ to have value group $\ZZ$. In Case~(i), take projection coordinates $x_0, \dots, x_n$ with $x_0(p) \neq 0$ and $x_1(p) = \dots = x_n(p) = 0$, completed by $z$ vanishing at $p$. In Case~(ii), since $(\partial_e F)|_Z = x_0^D \neq 0$, $e$ lies outside the $2$-plane of $Z$; take $x_0, x_1$ on $Z$ and $x_2, \dots, x_n$ vanishing on $Z$, all annihilating $e$, completed by $z$ with $\partial_e z = 1$ and $z|_Z = 0$. In both cases $x_0, \dots, x_n$ are algebraically independent in $R^X$ and $w(x_0) = 0$. Identify sections in degree $m$ with rational functions by dividing by $x_0^m$.

Let $\nu$ be the Gauss extension of $w$ to $\CC(X)(t)$ with $\nu(t) = 1$, and set
\[
  \mathcal{S}_m := \bigl\{g \in R_m^X \otimes \CC[t, t^{-1}] \mid \nu(g) \ge 0\bigr\}, \quad B_m = \mathcal{S}_m / t\mathcal{S}_m, \quad \mathcal{Y} := \Proj_{\AAf^1} \mathcal{S}, \quad Y_0 := \Proj B,
\]
with normalization $Y \to Y_0$. Then $Y_0$ is integral and reduced, and $\nu = \ord_{Y_0}$ with residue field $\CC(Y)$. Dividing a divisible Cartier power of $x_0$ defines an effective relatively ample $\QQ$-Cartier divisor $\mathcal{H}$ on $\mathcal{Y}$, pulling back to $H$ on $Y$ with $H^n = d$. For large divisible $m$,
\begin{equation}
\label{eq:Bm-codim}
  B_m \subset H^0(Y, mH), \qquad h^0(Y, mH) - b_m = O(m^{n-1}).
\end{equation}
The Rees grading equips all objects with a $\GG_m$-action; a \emph{homogeneous basis} means an eigenbasis.

Let $U_m \subset B_m$ be the associated graded of $\CC[x_0, \dots, x_n]_m$, of dimension $\hh(m) := \binom{n+m}{n}$ ($\hh(m) = 0$ for $m < 0$). As rings of functions,
\begin{equation}
\label{eq:Um-Bm}
  \bigcup_{m \ge 0} U_m = \bigcup_{m \ge 0} B_m.
\end{equation}
Indeed, in Case~(i), $x_1/x_0, \dots, x_n/x_0$ are regular parameters of positive $w$-value; in Case~(ii), on $x_0 = 1$ the linear $z$-coefficient of $F$ along $Z$ is $1$, so solving successively expresses $z \in \CC[x_1][[x_2, \dots, x_n]]$ with truncations leaving arbitrarily high $w$-value remainders.

Let $l$ run through large factorials, and let $P_l$ be $1/l$ times the moving divisor of $U_l$ (represented via $1 \in U_l$), so $(P_l)_E = l^{-1}\max_{0 \neq g \in U_l} \frakp_E(g)$ where $\frakp_E(g) := -\ord_E(g)$. Choose $j$ sufficiently divisible so that $B_j$ defines a closed immersion of $Y_0$. Its pullback to the normalization $Y$ is base point free and defines a birational map onto its image. By~\eqref{eq:Um-Bm}, a basis of $B_j$ is contained, as a set of rational functions, in a common $U_{l_0}$ for $l_0$ sufficiently divisible. Thus $P_{l_0} \ge (j/l_0)H$ on a common model, and $U_\bullet$ satisfies conditions~(A) and~(B) of~\cite[Definitions~2.4 and~2.5]{LM09}. Multiplicativity and Fujita approximation~\cite[Theorem~3.5]{LM09} give a constant $c > 0$ such that
\begin{equation}
\label{eq:Pl-limits}
  cH \le P_l \le P_{l'} \le H \quad (l \mid l'), \qquad p_l := P_l^n \longrightarrow 1, \qquad p_l \le 1.
\end{equation}

\begin{lemma}[cf.\ {\cite[Corollary~2.10]{BJ20}}]
\label{lem:unif-mult}
Given $\eta > 0$, for all sufficiently large and divisible $m$, every nonnegative linearly bounded multiplicative filtration $\FF$ on $B$ satisfies $S_m(\FF) \le (1 + \eta) S(\FF)$.
\end{lemma}

\begin{proof}
Pass to a Veronese subring generated in degree one, rescaling degrees and weights by the same factor. At a smooth point of $Y_0$ where normalization is an isomorphism, take the lowest-monomial valuation in local embedding parameters, ordered first by total degree and then lexicographically. It has one-dimensional leaves. Its value semigroup generates the full lattice, since local embedding parameters can be chosen as ratios of linear sections with a common denominator nonvanishing at the point. The values are linearly bounded, as is seen by intersecting a section divisor with general hyperplanes through the point. Let $K_0$ be its Okounkov body. By~\cite[Proposition~2.1]{LM09}, the normalized counting measures $\sigma_m$ of the scaled values converge weakly to the uniform probability measure $\sigma$ on $K_0$, since the semigroup values occupy asymptotically all the lattice points of $m K_0$.

Let $G$ be the upper envelope of the closed convex hull of the vertical segments from zero to the supremal normalized filtration weights at the scaled values. A basis adapted to both filtrations gives $S_m(\FF) \le \int_{K_0} G\,\mathrm{d}\sigma_m$. Write $M := \max_{K_0} G$; if $M = 0$, the assertion is immediate. For $0 \le t < M$, let $\Delta_t$ be the body of the graded series with pieces $\FF^{mt} B_m$. Choose a homogeneous element $s$ of slope strictly greater than $t$. For any fixed nonzero homogeneous $g$, both $s^k$ and $s^k g$ belong to this series for all sufficiently large $k$, so its value semigroup generates the full lattice. Products approximating rational convex combinations give
\[
  \{G > t\} \subseteq \Delta_t \subseteq \{G \ge t\}.
\]
The outer sets have the same volume for almost every $t$, since only countably many level sets have positive volume. For $0 \le t < M$,~\cite[Proposition~2.1]{LM09} therefore gives $\dim \FF^{mt} B_m / \dim B_m \to \sigma(\{G \ge t\})$ for almost every $t$. By the layer-cake formula and dominated convergence,
\[
  S(\FF) = \lim_{m \to \infty} \int_0^M \frac{\dim \FF^{mt} B_m}{\dim B_m}\,\mathrm{d}t = \int_{K_0} G\,\mathrm{d}\sigma
\]
(compare~\cite[(1.8), Remark~1.8, and Theorem~1.9]{BC11}).

Dividing the weights by $M$, we may assume $M = 1$. Homotheties centered at a maximum point give $\int_{K_0} G\,\mathrm{d}\sigma \ge 1/N$. On each compact subset of the interior of $K_0$, the concave functions $0 \le G \le 1$ are uniformly Lipschitz. Choose a continuous cutoff $\chi$ supported in the interior and equal to $1$ outside a boundary layer of arbitrarily small $\sigma$-measure. The functions $\chi G$ form a precompact family in the uniform norm, so weak convergence is uniform on this family, while the remaining integrals are bounded by the integrals of $1 - \chi$. Thus $\int_{K_0} G\,\mathrm{d}\sigma_m \le \int_{K_0} G\,\mathrm{d}\sigma + o(1)$ uniformly in $G$. Choosing the uniform error at most $\eta/N$ now gives $S_m(\FF) \le (1 + \eta) S(\FF)$, as claimed.
\end{proof}

Fix a rational top form $\omega_X$ with $\Div_X \omega_X = -r(x_0 = 0)$. Then $\Omega := t^{-A_X(w)} \frac{\mathrm{d}t}{t} \wedge \omega_X$ has a simple pole along $Y_0$, with $\GG_m$-eigenvector residue $\omega := \Res_{Y_0}(\Omega)$ on $Y$. For every prime divisor $E$ over $Y$, put $h_E := \ord_E H$, $a_E := -1 - \ord_E \omega$, and set $\chi_E := 0$ in Case~(i) and $\chi_E := \max(0, \frakp_E(x_1/x_0))$ in Case~(ii), so $0 \le \chi_E \le (P_l)_E \le h_E$.

\begin{lemma}
\label{lem:first-var}
Given $\eta > 0$, there exist a lower bound and a divisibility condition on $m$, independent of $l$, $E$, and $\mathcal{B}_m$, such that for every sufficiently large factorial $l$, every such $m$, every homogeneous basis $\mathcal{B}_m$ of $B_m$, and every prime divisor $E$ over $Y$,
\begin{equation}
\label{eq:aE-bound}
  a_E \le \theta\Biggl(\frac{\sum_{g \in \mathcal{B}_m} \max(0, \frakp_E(g))}{m b_m} + \eta h_E\Biggr) + \beta (P_l)_E.
\end{equation}
If $E$ is $\GG_m$-invariant and $h_E = 0$, then $a_E < 0$.
\end{lemma}

\begin{proof}
Take a log resolution of $\mathcal{Y}$ where the smooth strict transform $Y'$ of $Y_0$ carries $E$ and $t, \mathcal{H}, \Omega$ have snc supports. Near $\eta_E$, take regular parameters $z, y$ with $Y' = (z = 0)$ and $E = (y = 0)$ on $Y'$. As $w(x_0) = 0$, $\mathcal{H}$ has no $Y'$-component, so locally $t = (\text{unit})\, z y^k$, $\mathcal{H} = h_E(y = 0)$, and $\Omega$ has coefficient $(\text{unit})\, y^{-a_E}$ in a logarithmic basis containing $\mathrm{d}z/z, \mathrm{d}y/y$.

For small rational $\epsilon > 0$, the monomial valuation $\tilde{u}$ giving $(z, y)$ weights $(1 - k\epsilon, \epsilon)$ satisfies $\tilde{u}(t) = 1$, $\tilde{u} \to \nu$ pointwise, and restricts to a divisorial valuation $u$ on $\CC(X)$ (Lemma~\ref{lem:lord-restrict}). For $0 \neq f \in R_j^X$, put $G_f := t^{-w(f)} f/x_0^j$, and choose $b > 0$ sufficiently divisible so that $\OO_{\mathcal{Y}}(bj)$ is invertible and $x_0^{bj}$ defines $bj\mathcal{H}$. Since $(t^{-w(f)} f)^b \in \mathcal{S}_{bj}$, we have $\Div(G_f^b) + bj\mathcal{H} \ge 0$ after pullback to the resolution. Applying $\tilde{u}$ and dividing by $b$ yields $\tilde{u}(G_f) \ge -j\epsilon h_E$, i.e., $u(f/x_0^j) \ge w(f) - j\epsilon h_E$, with equality $w(f) + \epsilon\ord_E(\inval_w f)$ for fixed $f$ and $\epsilon \ll 1$. Among the coordinate ratios to $x_0$, the minimum $u$-value is $-\epsilon \chi_E$, so $u(x_0) = \epsilon\chi_E$ as a section, giving
\begin{align}
  u(f) &\ge w(f) - j\epsilon(h_E - \chi_E), \label{eq:u-lower} \\
  u(f) &= w(f) + \epsilon\bigl(\ord_E(\inval_w f) + j\chi_E\bigr) \qquad (\text{fixed } f,\ \epsilon \ll 1). \label{eq:u-exact}
\end{align}

From $\lord_{\tilde{u}}(\frac{\mathrm{d}t}{t} \wedge \omega_X) = A_X(w) - \epsilon a_E$ and~\eqref{eq:log-discrep-lord}, we get $A_X(u) - r u(x_0) \le A_X(w) - \epsilon a_E$. For any $0 \neq g \in U_1$, we have $g^l \in U_l$ and $1 \in U_l$, so $\max\{0, \frakp_E(g)\} \le (P_l)_E$. Setting $p_E^\Delta := \sum b_\alpha \max(0, \frakp_E(l_\alpha))$ for the initial forms $l_\alpha \in U_1$ of the boundary equations, optimality of $w$ yields $\theta(S_{H_X}(u) - S_{H_X}(w)) \le \epsilon(r\chi_E - a_E + p_E^\Delta)$. The quotient filtration $\FF_\epsilon$ on $B$ giving $\bar{f} \in \gr_w^b R_j^X$ weight $\epsilon^{-1}(\max_{\inval_w f = \bar{f}} u(f) - b) + j(h_E - \chi_E)$ is nonnegative by~\eqref{eq:u-lower}, multiplicative, and linearly bounded, with
\[
  S(\FF_\epsilon) = \frac{S_{H_X}(u) - S_{H_X}(w)}{\epsilon} + h_E - \chi_E \le h_E + \frac{\beta(P_l)_E - a_E}{\theta},
\]
since $(r - \theta)\chi_E + p_E^\Delta \le \beta(P_l)_E$ in both cases. First fix $m$ via Lemma~\ref{lem:unif-mult} (independently of $l$, $E$, and $\mathcal{B}_m$), then fix $E$, $\mathcal{B}_m$, and one lift of each element of $\mathcal{B}_m$, and finally choose $\epsilon > 0$ small enough that~\eqref{eq:u-exact} holds on these finitely many lifts (no uniformity of $\epsilon$ across all lifts is needed). With $\bar{p} := \frac{1}{m b_m}\sum_{g \in \mathcal{B}_m} \frakp_E(g)$, Lemma~\ref{lem:unif-mult} yields $h_E - \bar{p} \le (1 + \eta)(h_E + (\beta(P_l)_E - a_E)/\theta)$, i.e.,
\begin{equation}
\label{eq:aE-signed}
  a_E \le \beta(P_l)_E + \frac{\theta}{1 + \eta}(\eta h_E + \bar{p}).
\end{equation}
Replacing $\frakp_E(g)$ by $\max(0, \frakp_E(g))$ and dropping $1 + \eta$ gives~\eqref{eq:aE-bound}. If $E$ is $\GG_m$-invariant and $h_E = 0$, then $(P_l)_E = 0$ and every $\frakp_E(g) \le 0$; picking a high-degree eigensection vanishing on the proper closed image of $c_Y(E)$ in $Y_0$ makes $\bar{p} < 0$, so~\eqref{eq:aE-signed} gives $a_E < 0$.
\end{proof}

\subsection{Adjoint lifting and intersection bounds}
\label{subsec:adjoint-lift}

\begin{lemma}
\label{lem:adjoint-lift}
For fixed $l$, on any sufficiently high smooth model $W$ of $Y$ and any real $T > 0$,
\begin{equation}
\label{eq:adjoint-lift}
  h^0\bigl(W, K_W + \lceil T P_l \rceil\bigr) \le \hh\bigl(\lceil T \rceil - N\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $\frako := \CC[t]_{(t)}$, $K := \CC(t)$, and choose a $w$-adapted basis of $\CC[x_0, \dots, x_n]_l$ containing $x_0^l$. The elements $t^{-w(g)} g$ span the saturated sublattice $K[x_0, \dots, x_n]_l \cap (\mathcal{S}_l \otimes_{\CC[t]} \frako)$ reducing to $U_l$. Let $\mathcal{G}$ be the normalization of the closure of the graph on $\PP^n_{\frako}$ of the rational map defined by these basis elements; it has generic fiber $\PP^n_K$. The restriction $\nu|_{K(\PP^n)}$ has value group $\ZZ$ and center on $\mathcal{G}$ inside the affine target chart $x_0^l \neq 0$, where the coordinate ratios reduce to a basis of $U_l$ generating $\CC(Y)$. Thus the center is a special-fiber component of multiplicity $1$ (since $\nu(t) = 1$) whose normalized order is $\nu|_{K(\PP^n)}$.

Equipping $\PP^n_{\AAf^1}$ with the $\GG_m$-action trivial on $\PP^n$ and weight $1$ on $t$ makes the map equivariant for diagonal target weights $-w(g)$, matching the Rees action on $Y$. Let $D_{\mathrm{tar}}$ denote the pullback to the normalized graph of the target hyperplane corresponding to $x_0^l$. Take a $\GG_m$-equivariant projective log resolution of the reduced union of the special fiber and $\Supp D_{\mathrm{tar}}$ on the normalized graph over a neighborhood of $0 \in \AAf^1$. We may take it to be an isomorphism over the generic fiber, where the reduced pair is a projective space with a hyperplane. Localize at $(t)$ and denote the resulting morphism by $p \colon \mathcal{W} \to \Spec \frako$, and let $C$ be the smooth strict transform of the component identified above. Let $\mathcal{L}$ be $1/l$ times the pullback of $D_{\mathrm{tar}}$; it is effective, $p$-nef, $p$-big, has no component $C$, and satisfies $\mathcal{L}|_C = P_l$ and $\mathcal{L}|_{\PP^n_K} = (x_0 = 0)$.

Choose rational $0 < T_0 \le T$ with $\lceil T_0 \mathcal{L} \rceil = \lceil T\mathcal{L} \rceil$, and set $\Delta_{\mathcal{W}} := \lceil T_0\mathcal{L} \rceil - T_0\mathcal{L}$ and $N_{\mathcal{W}} := K_{\mathcal{W}} + \lceil T\mathcal{L} \rceil$. Then $\Delta_{\mathcal{W}}$ is an effective snc boundary with coefficients in $[0, 1)$, $N_{\mathcal{W}} - (K_{\mathcal{W}} + \Delta_{\mathcal{W}}) = T_0\mathcal{L}$ is $p$-nef and $p$-big, and $\Spec \frako$ is affine. Hence~\cite[Theorem~A(i)]{Mur25} yields $H^1(\mathcal{W}, N_{\mathcal{W}}) = 0$, so adjunction along $C$ gives a surjection $H^0(\mathcal{W}, N_{\mathcal{W}} + C) \twoheadrightarrow H^0(C, K_C + \lceil T\mathcal{L} \rceil|_C)$ killing $t \cdot H^0(\mathcal{W}, N_{\mathcal{W}} + C)$. The source is a free $\frako$-module of rank $h^0(\PP^n_K, \OO(\lceil T \rceil - N)) = \hh(\lceil T \rceil - N)$. Since $\lceil T\mathcal{L} \rceil|_C \ge \lceil T P_l \rceil$, this proves~\eqref{eq:adjoint-lift} on $C$, and pushing top forms forward extends it to any higher smooth model $W$.
\end{proof}

Let $Q$ be a $\GG_m$-invariant effective semiample $\QQ$-divisor on an equivariant smooth model with $Q \le C_0 H$ and $Q_E \ge a_E$ for every prime $E$ over $Y$. Set $\mathcal{R}(T; Q) := \bigcup_l H^0(\lfloor T P_l - Q \rfloor)$ and $\mathcal{R}(T) := \mathcal{R}(T; 0)$. For $T' > T \ge 0$ and $g \in H^0(\lfloor T P_l - Q \rfloor)$, we claim that $g\omega \in H^0(W, K_W + \lceil T' P_l \rceil)$. It suffices to check the poles on a sufficiently high equivariant smooth common model $W$. For a prime divisor $E$ on $W$ with $(P_l)_E > 0$, the integer $\frakp_E(g) + a_E$ is strictly less than $T'(P_l)_E$, whence
\[
  \frakp_E(g) + a_E + 1 \le \lceil T'(P_l)_E \rceil.
\]
If $(P_l)_E = 0$, then $h_E = 0$ by~\eqref{eq:Pl-limits} and $\frakp_E(g) \le 0$; for invariant $E$ we have $a_E \le -1$ by Lemma~\ref{lem:first-var}, while for a non-invariant prime on $W$ we have $a_E = -1$, since the divisor of the eigenform $\omega$ on $W$ is invariant. For any fixed nonintegral $T > 0$, since $\mathcal{R}(T; Q) \subset H^0(Y, \lfloor TH \rfloor)$ is finite-dimensional and the factorial sequence is directed, a single $l$ contains a full basis of $\mathcal{R}(T; Q)$. Choosing $T' > T$ with $\lceil T' \rceil = \lfloor T \rfloor + 1$ and using $U_{\lfloor T \rfloor} \subset \mathcal{R}(T)$ and Lemma~\ref{lem:adjoint-lift} gives
\begin{equation}
\label{eq:dim-gap}
  \dim \mathcal{R}(T) - \dim \mathcal{R}(T; Q) \ge \hh(\lfloor T \rfloor) - \hh(\lfloor T \rfloor - n).
\end{equation}

\begin{lemma}
\label{lem:dim-to-inter}
If moreover $Q \ge c' H$ for some $c' > 0$, then $n \le \lim_{l \to \infty} Q P_l^{n-1}$.
\end{lemma}

\begin{proof}
For $I \in \{0, Q, J\}$, set $I_M(I) := \int_0^M (\dim \mathcal{R}(T) - \dim \mathcal{R}(T; I))\,\mathrm{d}T$. Integrating~\eqref{eq:dim-gap} gives $I_M(Q) \ge n M^n / n! + o(M^n)$. Pick $b \in \ZZ_{>0}$ so $J := bQ$ is integral, base point free, and birational, and take a very general smooth irreducible $G = \Div(s) + J$ ($s \in H^0(J)$) pulling back to its strict transform on the countably many models for $l$. Then $\ker\{\mathcal{R}(T) \to \CC(G)\} = s\mathcal{R}(T; J)$. Put $V_j := \operatorname{im}(\mathcal{R}(j) \to \CC(G))$. On a fixed smooth model, the series $\mathcal{R}(j)$ is bounded by $j\lceil H \rceil$, and the same holds after restriction to $G$. The high-degree projected systems $U_m$ are birational onto their images, and their restrictions to a very general $G$ remain birational; hence both $\mathcal{R}(\bullet)$ and $V_\bullet$ satisfy~\cite[Definitions~2.4 and~2.5]{LM09}. For fixed $j$, lift a basis of $V_j$ to a common level $P_l$. Products of $a$ such lifts restrict to sections bounded by $aj P_l|_G$ for sufficiently divisible $a$, so the normalized volume of the series generated in degree $j$ is at most $J P_l^{n-1}$. Applying~\cite[Theorem~3.5]{LM09} yields $\vol(V_\bullet) \le \lim_l J P_l^{n-1}$; since the image of $\mathcal{R}(T)$ lies in $V_{\lceil T \rceil}$, we get $I_M(J) \le (\lim_l J P_l^{n-1}) M^n / n! + o(M^n)$. The same argument on the ambient model gives $\vol(\mathcal{R}(\bullet)) \le \sup_l P_l^n = 1$, and the reverse inequality follows from $U_j \subset \mathcal{R}(j)$.

Define $\theta_I(g) := \inf\{T \ge 0 \mid g \in \mathcal{R}(T; I)\}$ on $\bigcup_T \mathcal{R}(T)$. By~\eqref{eq:Pl-limits}, $J \le C_1 P_l$, so $\theta_0 \le \theta_Q \le \theta_J \le \theta_0 + C_1$ and $\theta_Q \le (1 - 1/b)\theta_0 + \theta_J/b$. Using a basis $\{g_i\}$ of $\mathcal{R}(M)$ adapted to $\theta_0$ and $\theta_J$ gives
\[
  I_M(Q) \le \sum_i \bigl(\min\{\theta_Q(g_i), M\} - \theta_0(g_i)\bigr) \le b^{-1} I_M(J) + C_1\bigl(\dim \mathcal{R}(M) - \dim \mathcal{R}(M - C_1 - 1)\bigr).
\]
Since $\vol(\mathcal{R}(\bullet)) = 1$, the error is $o(M^n)$, giving $n \le b^{-1}\lim_l J P_l^{n-1} = \lim_l Q P_l^{n-1}$.
\end{proof}

\subsection{A basis adapted to polar divisors and proof of Proposition~\ref{prop:proj}}
\label{subsec:polar-basis}

Fix $P := P_l$ and $p_* := P^n$. On a $\GG_m$-equivariant smooth model $W$, write $H = \sum_i h_i E_i$, $P = \sum_i c_i E_i$, $d_i := E_i P^{n-1}$ ($0 < c_i \le h_i$, $\sum c_i d_i = p_*$). For $0 \neq g \in B_m$, let $\Pi(g)$ be the pullback of $\infty \in \PP^1$ under the resolved map $[1 : g]$ (zero if constant); then $\Pi(g)$ is effective and semiample with $\Pi(g)_E = \max(0, \frakp_E(g))$, $\Pi(g) \le mH$, and $\Pi(g) P^{n-1} = \sum_i d_i \max(0, \frakp_{E_i}(g))$.

\begin{lemma}
\label{lem:polar-basis}
Given $\varepsilon_0 > 0$, for every sufficiently large divisible $m$ there is a homogeneous basis $\mathcal{B}_m$ of $B_m$ such that
\begin{equation}
\label{eq:polar-basis}
  \frac{\sum_{g \in \mathcal{B}_m} \Pi(g) P^{n-1}}{m b_m} \le p_* + \frac{d - 2p_*}{N} + \varepsilon_0.
\end{equation}
\end{lemma}

\begin{proof}
Note $n \ge d - 1 \ge 2$. Intersect all subspaces below with $B_m$ (codimension $O(m^{n-1})$ by~\eqref{eq:Bm-codim}) and pick eigenbases.

First, adapt a basis of $H^0(W, mP)$ to $H^0(W, \lfloor mtP \rfloor)$ ($0 \le t \le 1$). A vector appearing at $t$ has $\Pi(g) P^{n-1} \le m t p_*$, giving $\limsup_m \frac{\sum_{\text{first}} \Pi(g) P^{n-1}}{m^{n+1}/n!} \le p_* \int_0^1 (p_* - p_* t^n)\,\mathrm{d}t = \frac{n p_*^2}{N}$.

Second, choose $s_i > 0$ with $\sum_i d_i s_i = 1$, and set $L_t := \sum_i \min(h_i, c_i + s_i t) E_i$, $V(t) := \vol(L_t)$, and $T_i := (h_i - c_i)/s_i$ ($t \ge 0$). Completing the basis via $H^0(W, \lfloor m L_t \rfloor)$ gives
\[
  \limsup_{m \to \infty} \frac{\sum_{\text{second}} \Pi(g) P^{n-1}}{m^{n+1}/n!} \le (d - p_*) p_* + \int_0^\infty t V'(t)\,\mathrm{d}t.
\]
By~\cite[Theorems~A and~B]{BFJ09}, off the breakpoints $T_i$, $V'(t) = \sum_i s_i f_i(t)$, where $f_i(t) := n\langle L_t^{n-1} \rangle \cdot E_i$ for $0 \le t < T_i$ and $0$ for $t \ge T_i$, with $f_i(0) = n d_i$ if $T_i > 0$. For $0 \le t_0, t_1 < T_i$, $u \in [0, 1]$, and $t = (1 - u)t_0 + u t_1$, the divisor $L_t - (1 - u)L_{t_0} - u L_{t_1}$ is effective with zero $E_i$-coefficient. When $f_i(t_0), f_i(t_1) > 0$, $E_i$ lies outside both augmented base loci~\cite[Theorem~4.15]{BFJ09}; for rational slopes and parameters, multiplication by the defining section of this effective difference after clearing denominators preserves nonzero restrictions to $E_i$, so $L_t$ is also $E_i$-big and the restricted Brunn--Minkowski inequality via Okounkov bodies~\cite[Lemma~2.16, Theorem~2.13, Corollary~4.22, and Example~4.24]{LM09} gives
\[
  f_i\bigl((1 - u)t_0 + u t_1\bigr)^{1/(n-1)} \ge (1 - u) f_i(t_0)^{1/(n-1)} + u f_i(t_1)^{1/(n-1)}.
\]
For real data, approximate the slopes $s_j$ and the parameters $t_0, t_1, u$ simultaneously by rational ones; continuity of the positive intersection product on the big cone~\cite[Proposition~2.9]{BFJ09} preserves positivity at the two endpoints for close enough approximations, and both endpoints stay below the corresponding breakpoint. Passing to the limit gives the same inequality. Thus the positive set of $f_i$ in $[0, T_i)$ is an interval containing $0$ whenever $d_i > 0$ and $T_i > 0$.

For $d_i > 0$ and $I_i := \int_0^\infty f_i(t)\,\mathrm{d}t > 0$, compare $f_i$ with $\varphi_i(t) := n d_i (1 - t d_i / I_i)_+^{n-1}$, which has the same initial value and integral. If the positive interval of $f_i$ extended beyond $I_i / d_i$, concavity would force $f_i \ge \varphi_i$ throughout $[0, I_i / d_i]$ with positive tail mass beyond $I_i/d_i$, contradicting equal integrals. On the common positive interval, $f_i^{1/(n-1)} - \varphi_i^{1/(n-1)}$ is a concave function starting at $0$, so $f_i - \varphi_i$ changes sign from nonnegative to nonpositive at most once, giving
\begin{equation}
\label{eq:first-moment}
  \int_0^\infty t f_i(t)\,\mathrm{d}t \le \frac{I_i^2}{N d_i}.
\end{equation}
Fix $\gamma > 0$. Take $s_i$ large (and fixed) so $T_i \le \gamma$ whenever $d_i = 0$. On $I := \{i \mid d_i > 0\} \neq \varnothing$, put $a_i := s_i d_i$ and
\[
  \Delta_\gamma := \Bigl\{a \in \RR^I \;\Big|\; a_i \ge \frac{\gamma}{|I|(d - p_* + \gamma)} \text{ for all } i \in I,\ \sum_{i \in I} a_i = 1\Bigr\}.
\]
For $i \in I$, the substitution $u = s_i t$ expresses $m_i(a) := s_i \int_0^\infty f_i(t)\,\mathrm{d}t$ as
\[
  m_i(a) = n \int_0^{h_i - c_i} \bigl\langle L_{u/s_i(a)}(a)^{n-1} \bigr\rangle \cdot E_i\,\mathrm{d}u
\]
(where $\sum_{\text{all } i} m_i = d - p_*$ and the upper-endpoint value is immaterial). On $\Delta_\gamma$, the slopes are continuous and bounded away from zero, and all divisor classes in the integral dominate the big divisor $P$ and vary in a compact subset of the big cone; by~\cite[Proposition~2.9]{BFJ09}, the integrand is jointly continuous, so $m_i$ is continuous on $\Delta_\gamma$. The continuous map $a_i \mapsto (m_i + \gamma/|I|)/(\sum_{j \in I} m_j + \gamma)$ preserves $\Delta_\gamma$. By Brouwer's fixed point theorem, a fixed point gives $I_i = m_i / s_i \le (d - p_* + \gamma) d_i$ for all $i \in I$. By~\eqref{eq:first-moment},
\[
  \int_0^\infty t V'(t)\,\mathrm{d}t \le \sum_{i \in I} s_i \frac{I_i^2}{N d_i} + \gamma(d - p_*) \le \frac{(d - p_* + \gamma)^2}{N} + \gamma(d - p_*).
\]
Choosing $\gamma \ll 1$ and $m \gg 1$, and combining both parts via $\frac{1}{d}(\frac{n p_*^2}{N} + (d - p_*)p_* + \frac{(d - p_*)^2}{N}) = p_* + \frac{d - 2p_*}{N}$, yields~\eqref{eq:polar-basis}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:proj}]
We first claim that for any nef $Q$ on any smooth model with $0 \le Q \le C H$ ($C$ fixed),
\begin{equation}
\label{eq:unif-comp}
  0 \le Q(P_{l'}^{n-1} - P_l^{n-1}) \le o_l(1) \qquad (l \mid l')
\end{equation}
uniformly in $l'$ and $Q$. Put $A := P_l$, $A' := P_{l'}$, $F_* := A' - A \ge 0$, and let $M$ be any product of $n - 2$ factors from $\{A, A'\}$. Telescoping $(A')^n - A^n \le 1 - p_l$ gives $0 \le F_* A M, F_* A' M \le 1 - p_l$, $|F_*^2 M| \le 1 - p_l$, $A^2 M \ge p_l$, $0 \le Q A M \le Cd$, and $Q^2 M \ge 0$. Applying the mixed Hodge index theorem to $(U, V) := U V M$ on $A^\perp$ gives
\[
  \biggl|(F_*, Q) - \frac{(F_*, A)(Q, A)}{(A, A)}\biggr|^2 \le \biggl(\frac{(F_*, A)^2}{(A, A)} - (F_*, F_*)\biggr)\biggl(\frac{(Q, A)^2}{(A, A)} - (Q, Q)\biggr) = o_l(1),
\]
uniformly in $l'$ and $Q$; summing over the $n - 1$ mixed products proves~\eqref{eq:unif-comp}.

Fix small rationals $\eta, \varepsilon_0 > 0$ and $\theta' \ge \theta$ with $\theta' - \theta < \eta$ (note $\beta \in \QQ$ in Case~(ii) by~\cite[Theorem~1.2]{LXZ22}). Given $l$, take $m$ and $\mathcal{B}_m$ from Lemmas~\ref{lem:first-var} and~\ref{lem:polar-basis}, and set
\[
  Q := \theta'\biggl(\frac{1}{m b_m} \sum_{g \in \mathcal{B}_m} \Pi(g) + \eta H\biggr) + \beta P_l.
\]
Then $\theta'\eta H \le Q \le (\theta'(1 + \eta) + \beta) H$ and $Q_E \ge a_E$ for all $E$. Lemma~\ref{lem:dim-to-inter} and~\eqref{eq:unif-comp} yield
\[
  n \le \lim_{l' \to \infty} Q P_{l'}^{n-1} \le Q P_l^{n-1} + o_l(1) \le \theta'\biggl(p_l + \frac{d - 2p_l}{N} + \varepsilon_0 + \eta d\biggr) + \beta p_l + o_l(1).
\]
Letting $l \to \infty$ via~\eqref{eq:Pl-limits} and then $\eta, \varepsilon_0 \to 0$ gives~\eqref{eq:proj-est}.
\end{proof}

\section{Moving the center to a general closed point}
\label{sec:move}

\begin{proposition}
\label{prop:move-center}
If a divisorial valuation $w$ computes $\lambda := \delta_{H_X}(X) \le r$, with $\rho := \lambda/N$ and $s := \dim c_X(w)$, then
\begin{equation}
\label{eq:move-center}
  s(1 - \rho) \ge \min\{r - n\rho,\, n - (n + D)\rho\}, \qquad s \ge \min\{r/D,\, D - 1\}.
\end{equation}
\end{proposition}

\begin{proof}
Write $Z := c_X(w)$, $R_m^X := H^0(X, mH_X)$, $b_m := \dim R_m^X$, and $S := S_{H_X}$. By Theorem~\ref{thm:inputs}(ii) and Proposition~\ref{prop:proj}(i), $s \ge 1$. Normalize $w = \ord_E$ ($E$ smooth on a smooth model $X'$). For a general closed point $p \in Z$, the generic point $\xi$ of a fiber component $E_p$ is smooth for $E \to Z$ and avoids all other components of $K_{X'/X}$. Take a hyperplane $x_0$ missing $p$, linear-form ratios $y_1, \dots, y_s$ to $x_0$ forming regular parameters on $Z$ at $p$, and a local equation $z$ of $E$ at $\xi$. The monomial valuation $v_\epsilon$ on $\OO_{X', \xi}$ with weights $(1, \epsilon, \dots, \epsilon)$ ($0 < \epsilon < 1$ rational) is divisorial with center $p$, and satisfies $A_X(v_\epsilon) = A_X(w) + s\epsilon$, $v_\epsilon(\frakm_p) \ge \epsilon$, and $v_\epsilon \ge w$ on $\OO_{X, p}$ (in particular for every regular section trivialized by $x_0$).

Embedding $\gr_w^b R_m^X$ via $(z^{-b} g/x_0^m)|_E$ into $\widehat{\OO}_{E, \xi} \simeq \kappa(\xi)[[y_1, \dots, y_s]]$ and counting lowest monomials (total degree, then lex) with leading-coefficient $\CC$-multiplicities gives a multiset $\Lambda_m$ of size $b_m$. Multiplying from degree $m - j$ by the $j$-th power of the linear form for $y_i$ (of $w$-value $0$) yields $\#\{\alpha \in \Lambda_m \mid \alpha_i \ge j\} \ge b_{m-j}$, so $\sum_{\alpha \in \Lambda_m} |\alpha|/(m b_m) \ge s \sum_{j=1}^m b_{m-j}/(m b_m) \to s/N$. On fixed lifts of a basis realizing $\Lambda_m$, $v_\epsilon(g) = w(g) + \epsilon|\alpha|$ for $\epsilon \ll 1$.

For fixed rational $\epsilon > 0$, give a nonzero class $\bar{g} \in \gr_w^b R_l^X$ the weight
\[
  \epsilon^{-1}\Bigl(\max_{\inval_w g = \bar{g}} v_\epsilon(g) - b\Bigr),
\]
and denote the resulting quotient filtration by $\FF_\epsilon$. It is nonnegative since $v_\epsilon \ge w$ on $\OO_{X, p}$, multiplicative by taking products of lifts, and linearly bounded for each fixed $\epsilon$. A common adapted basis gives
\[
  S_l(\FF_\epsilon) = \frac{S_l(v_\epsilon) - S_l(w)}{\epsilon},
\]
and letting $l \to \infty$ gives the same identity for $S$. Now fix $\eta > 0$ and a sufficiently large divisible $m$ as in Lemma~\ref{lem:unif-mult}, independently of $\epsilon$. For all sufficiently small $\epsilon$, fixed lifts realizing $\Lambda_m$ give
\[
  (1 + \eta) S(\FF_\epsilon) \ge S_m(\FF_\epsilon) \ge \frac{\sum_{\alpha \in \Lambda_m} |\alpha|}{m b_m}.
\]
Thus
\[
  \liminf_{\epsilon \to 0^+} \frac{S(v_\epsilon) - S(w)}{\epsilon} \ge \frac{s}{1 + \eta} \frac{\sum_{j=1}^m b_{m-j}}{m b_m}.
\]
Letting $m \to \infty$ through these degrees and then $\eta \to 0$ proves
\begin{equation}
\label{eq:move-S}
  \liminf_{\epsilon \to 0^+} \frac{S(v_\epsilon) - S(w)}{\epsilon} \ge \frac{s}{N}.
\end{equation}

Suppose the first bound of~\eqref{eq:move-center} fails, and pick $\mu \in \QQ$ with
\begin{equation}
\label{eq:mu-range}
  s(1 - \rho) < \mu < \min\{r - n\rho,\, n - (n + D)\rho\}.
\end{equation}
Take a general line $\ell$ through $p$ meeting $X$ transversely at $d$ points; projection from a point of $\ell \setminus X$ gives a finite morphism $\pi \colon X \to \PP^n$ \'etale along $X \cap \ell$. Let $\Delta$ be $\mu/M$ times $M$ general hyperplanes through $\ell$ (pullbacks under $\pi$). Away from $X \cap \ell$, $\Delta$ is snc; blowing up $X \cap \ell$ resolves $\Delta$, so since $\mu < \min\{r, n\}$, $(X, \Delta)$ is klt log Fano for $M > \mu$.

By~\eqref{eq:move-S},~\eqref{eq:mu-range}, and $v_\epsilon(\Delta) \ge \mu\epsilon$, we may fix $\epsilon > 0$ such that
\[
  \frac{A_X(v_\epsilon) - v_\epsilon(\Delta)}{S(v_\epsilon)} \le \frac{A_X(w) + (s - \mu)\epsilon}{S(v_\epsilon)} =: \lambda_* < \lambda
\]
independently of $M$. Put $\theta := \delta_{H_X}(X, \Delta) \le \lambda_*$. Any valuation $u$ with center not in $X \cap \ell$ satisfies $u(\Delta) \le (\mu/M) A_X(u)$, hence $(A_X(u) - u(\Delta))/S(u) \ge (1 - \mu/M)\lambda > \lambda_*$ for $M \gg 1$. Since $\theta/(r - \mu) < N/n$ by~\eqref{eq:mu-range}, Theorem~\ref{thm:inputs}(ii) gives a finitely generated divisorial minimizer for $\theta$ centered at a point of $X \cap \ell$. Proposition~\ref{prop:proj}(i) then yields $n \le \theta(n + D)/N + \mu < (n + D)\rho + \mu < n$, a contradiction. Dividing~\eqref{eq:move-center} by $1 - \rho$ (decreasing in $\rho \le r/N$) gives $s \ge \min\{r/D, D - 1\}$.
\end{proof}

\section{An upper bound on the dimension of the center}
\label{sec:upper}

\begin{proposition}
\label{prop:dim-upper}
Let $Z_0 \subset X$ be an irreducible subvariety with $u := \dim Z_0 \ge 1$ and $2u + 1 \le n$. Every divisorial valuation $v$ over $X$ whose center contains $Z_0$ satisfies
\begin{equation}
\label{eq:dim-upper}
  \frac{A_X(v)}{S_{H_X}(v)} \ge \frac{N}{1 + D/(du)},
\end{equation}
with strict inequality if $c_X(v) = Z_0$.
\end{proposition}

Write $Z := Z_0$ and $c := n - u \ge u + 1$. Choose general linear coordinates $y_0, \dots, y_{u+1}$ and $z_0, \dots, z_{c-1}$ so that projection to $y$-space maps $Z$ finitely and birationally onto an integral hypersurface $Z' = (g(y) = 0) \subset \PP^{u+1}$ of degree $e := \deg Z$, the polars $P_i := (\partial F / \partial z_i)|_Z$ ($0 \le i \le u$) have no common zero on $Z$, and $z_0^d$ has nonzero coefficient in $F$. Near $\eta_Z$, $g = 0$ cuts out a smooth divisor on $X$.

Let $A := \CC[y]/(g)$ with normalization $\bar{A}$. Since $Z \to Z'$ is finite and birational with common degree-one element $y_0$, the homogeneous coordinate ring of $Z$ lies in $\bar{A}$; put $a_i := z_i|_Z \in \bar{A}_1$ and $v_i := z_i - a_i$. By monicity in $z_0$ after scaling,
\begin{equation}
\label{eq:T-Tbar}
  T := A[z]/(F) \subset \bar{T} := \bar{A}[z]/(F) = \bar{A}[v_0, \dots, v_{c-1}]/\bigl(F(y, a + v)\bigr).
\end{equation}
For $u + 1 \le k \le c$, let $T(k)$ be the ring on the right of~\eqref{eq:T-Tbar} modulo $(v_k, \dots, v_{c-1})$, with equation $\sum_{i=0}^{k-1} P_i v_i + O(v^2)$. Giving $v_0, \dots, v_u$ weight $1$, $v_{u+1}, \dots, v_{k-1}$ weight $2$, and $\bar{A}$ weight $0$ yields
\begin{equation}
\label{eq:gr-Tk}
  \gr T(k) = \bar{A}[v_0, \dots, v_{k-1}]/\Bigl(\sum_{i=0}^u P_i v_i\Bigr).
\end{equation}
Since $P_0, \dots, P_u$ have no common zero away from the cone vertex and $\dim \bar{A} = u + 1 \ge 2$, the linear relation is primitive at every height-one prime of $\bar{A}$, so~\eqref{eq:gr-Tk}, $T(k)$, and $T$ are domains by Gauss's lemma and normality of $\bar{A}$. Near the generic point of the zero section, $\Proj T(k)$ and the divisors $(v_{k-1} = 0)$ are smooth. Applying Lemma~\ref{lem:restrict} along $g$, Lemma~\ref{lem:finite-birat} to $T \subset T(c)$, and Lemma~\ref{lem:restrict} along $v_{c-1}, \dots, v_{u+1}$ reduces obtaining an asymptotic lower bound $N b_0$ on $X$ ($0 < b_0 \le 1$) to proving $(2u + 1) b_0$ on $T(u + 1)$.

Put $R^* := T(u + 1)$, $K := \CC(Z)$, $p_i := P_i / y_0^D$, $E := K^{u+1}/K(p_0, \dots, p_u)$, and $r_j := \dim_K \Sym^j E = \binom{j + u - 1}{u - 1}$. In ordinary degree $m = a + j$, the layer of normal order $j$ embeds (trivialized by $y_0^a$, negative degrees zero) as
\begin{equation}
\label{eq:Vaj}
  V_{a,j} := \frac{\bar{A}_a \otimes \CC[v]_j}{\bigl(\sum_{i=0}^u P_i v_i\bigr)(\bar{A}_{a-D} \otimes \CC[v]_{j-1})} \hookrightarrow \Sym^j E.
\end{equation}
Set $b_m^* := \dim R_m^*$ and $\rho_{a,j} := \dim_{\CC} V_{a,j}$.

\begin{lemma}
\label{lem:subspace-dim}
There exist $e_{a,j} \ge 0$ with $\sum_{a+j=m} e_{a,j} = O(m^{2u-1})$ such that every $\bar{K}$-subspace $W \subset \Sym^j E_{\bar{K}}$ satisfies
\begin{equation}
\label{eq:subspace-dim}
  \dim_{\CC}(V_{a,j} \cap W) \le \frac{\dim_{\bar{K}} W}{r_j}(\rho_{a,j} + e_{a,j}).
\end{equation}
\end{lemma}

\begin{proof}
Replace $P_0, \dots, P_u$ by variables $t_0, \dots, t_u$ on $\PP^u$, let $K_0 := \CC(\PP^u)$, let $E_0$ be the generic fiber of the universal quotient $\mathcal{Q} = \OO_{\PP^u}^{u+1}/\OO_{\PP^u}(-1)$, and set $U_{l,j} := (\CC[t]_l \otimes \CC[v]_j)/(\sum t_i v_i)(\CC[t]_{l-1} \otimes \CC[v]_{j-1}) \hookrightarrow \Sym^j E_0$ (trivialized by $t_0^l$; zero for $l < 0$). For $l \ge 0$ and $K_0$-subspaces $L \subset \Sym^j E_0$, put $d(L) := \dim_{\CC}(U_{l,j} \cap L)$ and $r(L) := \dim_{K_0} L$. Since $(U_{l,j} \cap L_1) + (U_{l,j} \cap L_2) \subseteq U_{l,j} \cap (L_1 + L_2)$, the function $d$ is supermodular:
\[
  d(L_1) + d(L_2) \le d(L_1 + L_2) + d(L_1 \cap L_2),
\]
and the corresponding identity holds for $r$ by modularity. Let $\mu$ be the maximum of $d(L)/r(L)$ over nonzero subspaces (which exists since $d(L)$ and $r(L)$ are bounded integers). Applying the inequality to two maximizers and using $d(L) \le \mu r(L)$ for their sum and intersection shows that the sum is again a maximizer. Thus the maximizer $L_*$ of largest rank is unique. Since the untwisted image in $\mathcal{E} := \Sym^j \mathcal{Q} \otimes \OO_{\PP^u}(l)$ is $\SL_{u+1}(\CC)$-stable and frame changes preserve $d$ and $r$, $L_*$ is $\SL_{u+1}(\CC)$-invariant. The corresponding rational section of $\Gr(r(L_*), \mathcal{E}) \to \PP^u$ is therefore regular everywhere, defining a nonzero $\SL_{u+1}(\CC)$-invariant subbundle of $\mathcal{E}$. As a point stabilizer acts on $\mathcal{Q}_x$ via $\GL_u(\CC)$ and $\Sym^j \mathcal{Q}_x$ is irreducible in characteristic zero, $L_* = \Sym^j E_0$, giving $\dim_{\CC}(U_{l,j} \cap W_0) \le (\dim_{K_0} W_0 / r_j)\dim_{\CC} U_{l,j}$ for all $W_0$. Projecting onto the first factor and inducting on $h$ yields, for every $K_0$-subspace $L \subset (\Sym^j E_0)^{\oplus h}$,
\begin{equation}
\label{eq:Ulj-h}
  \dim_{\CC}\bigl(U_{l,j}^{\oplus h} \cap L\bigr) \le \frac{\dim_{K_0} L}{r_j} \dim_{\CC} U_{l,j}.
\end{equation}

Now $P_0, \dots, P_u$ define a finite morphism $\Proj \bar{A} \to \PP^u$ of degree $h := [K : K_0]$, so $\bar{A}$ is a finite graded module over $S_0 := \CC[P_0, \dots, P_u]$ and $E = E_0 \otimes_{K_0} K$. For each $0 \le a_* < D$, write $a = a_* + lD$, regrade $S_0$ with $\deg P_i = 1$, put $b := y_0^{a_*} \in \bar{A}_{a_*} \setminus \{0\}$, and set $M'_l := \bar{A}_{a_* + lD}/(b P_0^l) \subset K$ and $S'_i := (S_0)_i / P_0^i$. Since $\bigcup_l M'_l$ spans $K$ over $K_0$ (for $x/y \in K$, $y$ divides some homogeneous $s \in S_0$ by integrality), choosing a $K_0$-basis $\xi_1, \dots, \xi_h$ of $K$ in a common $M'_C$ and clearing denominators of finitely many $S_0$-module generators gives $\alpha \in K_0^\times$ and a uniform $C$ with $\bigoplus_i \xi_i S'_{l-C} \subseteq M'_l$ and $\alpha M'_l \subseteq \bigoplus_i \xi_i S'_{l+C}$. Multiplying by $\CC[v]_j$ modulo $\sum t_i v_i = 0$ gives, for the common scalar rescaling $V'_{a,j}$ of~\eqref{eq:Vaj},
\[
  \bigoplus_{i=1}^h \xi_i U_{l-C, j} \subseteq V'_{a,j}, \qquad \alpha V'_{a,j} \subseteq \bigoplus_{i=1}^h \xi_i U_{l+C, j}.
\]
In particular $h\dim_{\CC} U_{l-C, j} \le \rho_{a,j}$. Since $\dim_{K_0}(W \cap \Sym^j E) \le h\dim_{\bar{K}} W$,~\eqref{eq:Ulj-h} gives~\eqref{eq:subspace-dim} with $e_{a,j} := h(\dim_{\CC} U_{l+C, j} - \dim_{\CC} U_{l-C, j}) \ge 0$. Because $\dim U_{l,j} = \binom{l+u}{u}\binom{j+u}{u} - \binom{l+u-1}{u}\binom{j+u-1}{u}$ has total degree at most $2u - 1$, each $e_{a,j}$ is $O((m+1)^{2u-2})$ for $l \ge C$ and $O((m+1)^u)$ for the boundedly many $a$ with $l < C$, so $\sum_{a+j=m} e_{a,j} = O(m^{2u-1})$.
\end{proof}

By~\eqref{eq:gr-Tk}, the bigraded Hilbert series $H(x, t) = H_{\bar{A}}(x)(1 - x^d t)(1 - xt)^{-(u+1)}$ of $\gr R^*$ satisfies $t\partial_t H|_{t=1} = H(x, 1)\bigl((u + 1)\frac{x}{1-x} - \frac{x^d}{1-x^d}\bigr)$. Since $b_m^* \sim C_* m^{2u}$ ($C_* > 0$), extracting $[x^m]$ gives
\begin{equation}
\label{eq:mean-normal}
  \gamma_m := \frac{\sum_{a+j=m} j\rho_{a,j}}{m b_m^*} \longrightarrow \gamma := \frac{u + D/d}{2u + 1}.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:dim-upper}]
We show that $R^*$ has asymptotic lower bound $u/\gamma$ at the generic point of the zero section $\Sigma$. If $u = 1$, the local ring at $\eta_\Sigma$ is a DVR. For each basis $\mathcal{B}$ of $R_m^*$, write $D_m(\mathcal{B}) = c_m(\mathcal{B})\Sigma + R'_m$ near $\eta_\Sigma$, with $\eta_\Sigma \notin \Supp R'_m$. We have $c_m(\mathcal{B}) \le \gamma_m$, with equality for a basis adapted to $\ord_\Sigma$. For fixed $0 < t < 1/\gamma$,~\eqref{eq:mean-normal} gives $t c_m(\mathcal{B}) \le t\gamma_m < 1$ for all sufficiently large $m$, uniformly in $\mathcal{B}$. This proves the required bound at $\eta_\Sigma$.

Assume $u > 1$. For a testing valuation, adapt a basis of $R_m^*$ to it and to vanishing order along the zero section. Blow up the zero section near its generic point, which has codimension $u$, and denote the exceptional divisor by $E'$ (with morphism $\pi \colon \widetilde{T} \to T := \Proj R^*$ and generic fiber $\PP^{u-1}_K$). Removing exceptional multiplicities restricts the basis to a divisor $\Gamma_m$ on the geometric generic fiber $\PP^{u-1}_{\bar{K}}$. For any divisorial valuation $v_0$ over $\PP^{u-1}_{\bar{K}}$, applying Lemma~\ref{lem:subspace-dim} to $W_t := \FF_{v_0}^t H^0(\PP^{u-1}_{\bar{K}}, \OO(j))$ and integrating over $t \ge 0$ gives
\[
  v_0(\Gamma_m) \le \frac{\sum_{a+j=m,\, j>0} (\rho_{a,j} + e_{a,j}) j S_j^{\PP}(v_0)}{m b_m^*}
  \le \bigl(\gamma + o_m(1)\bigr) \frac{A_{\PP}(v_0)}{u},
\]
using $u S_j^{\PP}(v_0) \le A_{\PP}(v_0)$ (Theorem~\ref{thm:det-finite} over $\bar{K}$ with $q = u, l = 2$),~\eqref{eq:mean-normal}, and the uniform bound $\sum_{a+j=m} j e_{a,j}/(m b_m^*) = O(m^{-1})$ from Lemma~\ref{lem:subspace-dim} (so the $o_m(1)$ error is independent of $v_0$ and the basis). Thus for $0 < t < u/\gamma$ and $m \gg 0$, $t\Gamma_m$ is log canonical on $\PP^{u-1}_{\bar{K}}$, so $t\widetilde{D}_m|_{E'}$ is log canonical over the generic point of the zero section. Since $\pi^*(K_T + t D_m) = K_{\widetilde{T}} + t\widetilde{D}_m + (t\gamma_m - u + 1)E'$ and $t\gamma_m < u$ for $m \gg 0$, inversion of adjunction~\cite{Kaw07} and properness of $\pi$ yield log canonicity downstairs.

Setting $b_0 := (1 + D/(du))^{-1} < 1$, the reduction above gives the lower bound $N b_0$ on $X$, and keeping the excess term $(1 - b_0/e) v(g)$ of~\eqref{eq:restrict-excess} at the first restriction along $g$ yields $A_X(v) \ge N b_0 S_{H_X}(v) + (1 - b_0/e) v(g)$, which is strict when $c_X(v) = Z$.
\end{proof}

\medskip
\noindent\textbf{Remark.}
The proof of Proposition~\ref{prop:dim-upper} gives the same asymptotic basis-type lower bound
\[
  \frac{n + 1}{1 + (d - 1)/(du)}
\]
at $\eta_{Z_0}$ for an integral hypersurface of degree $d$ and dimension $n$ smooth along $Z_0$, with $1 \le u = \dim Z_0 \le \lfloor(n - 1)/2\rfloor$. Indeed, the full polar system is base point free on $Z_0$, so $u + 1$ general polars have no common zero there. The finite projection and graded ring constructions above remain valid, and the adjunction arguments only require smoothness near the generic point in question.

\section{The center, the special fiber, and values of linear forms}
\label{sec:center}

Fix $d \ge 3$ and assume Theorem~\ref{thm:main} fails; choose a counterexample $X \subset \PP^{n+1}$ of least dimension $n$. Put $\lambda := \delta_{H_X}(X) \le r$, $\rho := \lambda/N$, let $w$ be a divisorial minimizer computing $\lambda$ (Theorem~\ref{thm:inputs}(ii)), and write $S_X := S_{H_X}(w) > 0$, $Z := c_X(w)$, and $s := \dim Z$.

\begin{proposition}
\label{prop:num-range}
We have $n \ge 4$, and exactly one of the following holds:
\begin{enumerate}
  \item $n \ge 5$, $\min\{r/D, D - 1\} \le s < r/d$, and
  \begin{equation}
  \label{eq:num-range}
    s \ge d - 2, \qquad n + 2 > dD, \qquad \rho > \frac{ds}{ds + D} > \frac{s}{s + 1}.
  \end{equation}
  \item $(n, d) = (4, 3)$, $\lambda = 3$, $\rho = 3/5$, and $s \in \{2, 3\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:move-center}, $s \ge 1$. If $n = 2$, then $d = 3$, $r = 1$, and $w$ is proportional to $\ord_C$ for an integral curve $C \subset X$ of degree $h := H_X \cdot C \ge 1$. Applying the Hodge index theorem to the positive part of the Zariski decomposition of $H_X - tC$ gives $\vol(H_X - tC) \le (3 - th)^2/3$ ($t < 3/h$), so $S_{H_X}(\ord_C) \le 1/h$, strictly when $h = 1$ (since $C^2 = -1$ and $H_X - tC$ is ample for $0 < t \ll 1$), contradicting $\lambda \le 1$.

Assume $n \ge 3$. If $(n, d) = (4, 3)$, choose an integral curve $C \subseteq Z$, taking $C = Z$ when $s = 1$. Proposition~\ref{prop:dim-upper} gives
\[
  \lambda = \frac{A_X(w)}{S_X} \ge \frac{5}{1 + 2/3} = 3,
\]
with strict inequality if $s = 1$. Since $\lambda \le r = 3$, we obtain $\lambda = 3$, $\rho = 3/5$, and $s \in \{2, 3\}$, proving~\textup{(ii)} in this case.

In all remaining cases, let $u := \min\{s, \lfloor(n - 1)/2\rfloor\} \ge 1$ and choose an integral subvariety $Z_0 \subseteq Z$ of dimension $u$. Proposition~\ref{prop:dim-upper} and $\lambda \le r$ give $u \le r/d$. For $d \ge 4$, we have
\[
  \lfloor(n - 1)/2\rfloor \ge \frac{n - 2}{2} > \frac{n - 2}{4} \ge \frac{r}{d}.
\]
For $d = 3$ and either $n = 3$ or $n \ge 5$, we likewise have $\lfloor(n - 1)/2\rfloor > (n - 1)/3 = r/d$. Thus $u = s$ and we may take $Z_0 = Z$. The strict part of Proposition~\ref{prop:dim-upper} gives $s < r/d$ and $\rho > ds/(ds + D)$. By Proposition~\ref{prop:move-center}, $s \ge \min\{r/D, D - 1\}$. Since $r/D > r/d$, we get $s \ge D - 1 = d - 2$, whence $n + 2 > dD \ge 6$ and $n \ge 5$. Finally, $ds/(ds + D) > s/(s + 1)$ since $D < d$, establishing~\textup{(i)}.
\end{proof}

\begin{proposition}
\label{prop:special-fiber}
Let a prime divisor valuation $w$ compute $\lambda = \delta_{H_X}(X) \le r$, and put $B := \gr_w R^X$. Then $Y := \Proj B$ is normal klt Fano, and there exists an ample integral $\QQ$-Cartier Weil divisor $H$ on $Y$ such that
\begin{equation}
\label{eq:special-fiber}
  -K_Y \sim rH, \qquad H^n = d, \qquad \delta_H(Y) = \lambda, \qquad B = \bigoplus_{m \ge 0} H^0(Y, mH).
\end{equation}
In particular, $B$ is normal.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:inputs}(iii) (including the untwisted endpoint $\lambda/r = 1$), $w$ induces a special test configuration $\mathcal{X} \to \AAf^1$ with integral normal klt Fano central fiber $Y'$ satisfying $\delta_{-K_{Y'}}(Y') = \lambda/r$, where $\mathcal{X}$ is normal klt, $-K_{\mathcal{X}/\AAf^1}$ is relatively ample, and $\ord_{Y'}$ restricts to $w$ on $\CC(X)$.

Choose $x_0 \in R_1^X$ with $w(x_0) = 0$, and let $\mathcal{D}$ be the closure of $(x_0 = 0) \times (\AAf^1 \setminus \{0\})$ in $\mathcal{X}$. Since $Y' = \Div(t)$ is integral, $r\mathcal{D} \sim -K_{\mathcal{X}/\AAf^1}$ on $\mathcal{X}$, so $\mathcal{D}$ is $\QQ$-Cartier and relatively ample. Since $\mathcal{X}$ is regular at every codimension $\le 1$ point of $Y'$, restricting $\mathcal{D}$ there and taking closure defines an integral $\QQ$-Cartier Weil divisor $H$ on $Y'$ with $-K_{Y'} \sim rH$. Flatness of $\mathcal{X} \to \AAf^1$ applied to a sufficiently divisible relatively ample Cartier multiple of $\mathcal{D}$ yields $H^n = d$, and scaling gives $\delta_H(Y') = \lambda$.

Put $D_m := m\mathcal{D}$. Locally on $\mathcal{X}$, the cyclic index cover for $\mathcal{D}$ is quasi-\'etale, hence klt and Cohen--Macaulay; its pushforward is a Cohen--Macaulay $\OO_{\mathcal{X}}$-module containing $\OO_{\mathcal{X}}(D_m)$ as a summand. Hence $\OO_{\mathcal{X}}(D_m)/t\OO_{\mathcal{X}}(D_m)$ is Cohen--Macaulay on $Y'$ (therefore reflexive by $S_1, S_2$) and agrees with $\OO_{Y'}(mH)$ in codimension one, giving
\begin{equation}
\label{eq:exact-Dm}
  0 \longrightarrow \OO_{\mathcal{X}}(D_m) \xrightarrow{\;\cdot t\;} \OO_{\mathcal{X}}(D_m) \longrightarrow \OO_{Y'}(mH) \longrightarrow 0.
\end{equation}
On a projective log resolution $\pi \colon W \to \mathcal{X}$ so that $\lceil L_m \rceil - L_m$ is snc for $L_m := \pi^*(D_m - K_{\mathcal{X}})$, setting $N_m := K_W + \lceil L_m \rceil$ gives $H^1(W, N_m) = 0$ by~\cite[Theorem~A(i)]{Mur25} (as $D_m - K_{\mathcal{X}} \simQ (m + r)\mathcal{D}$ is relatively ample over $\AAf^1$). Since $\mathcal{X}$ is klt, $\Div_{\mathcal{X}}(g) + D_m \ge 0$ implies $\Div_W(g) + N_m = \lceil \pi^*(\Div_{\mathcal{X}}(g) + D_m) + K_W - \pi^* K_{\mathcal{X}} \rceil \ge 0$, so $\pi_* \OO_W(N_m) = \OO_{\mathcal{X}}(D_m)$. By Leray, $H^1(\mathcal{X}, D_m) \hookrightarrow H^1(W, N_m) = 0$, so~\eqref{eq:exact-Dm} is surjective on global sections.

Trivialize over the punctured line using $x_0^m$. The extension condition across $Y'$ is $\GG_m$-invariant, so it may be tested on the weight components of each finite Laurent sum. Since $\ord_{Y'}|_{\CC(X)} = w$ and $\ord_{Y'}(t) = 1$, we obtain
\[
  H^0(\mathcal{X}, m\mathcal{D}) = \bigoplus_{j \in \ZZ} t^{-j} \FF_w^j R_m^X.
\]
Reduction modulo $t$, together with surjectivity on global sections in~\eqref{eq:exact-Dm}, identifies $H^0(Y', mH)$ with $\bigoplus_j \FF_w^j R_m^X / \FF_w^{j+1} R_m^X = B_m$. These identifications respect multiplication for all $m \ge 0$, whence $Y = \Proj B = Y'$. Finally, $B$ is normal, being the intersection in $\CC(Y')[z]$ of the Gauss valuation rings $\ord_E(g) + m\mult_E H \ge 0$ over all prime divisors $E$ of $Y'$.
\end{proof}

The weight-zero subring of $B$ is the homogeneous coordinate ring $\CC[Z]$; put $e_Z := \deg Z$.

\begin{proposition}
\label{prop:linear-forms}
In the setting of Proposition~\ref{prop:num-range}, the following assertions hold:
\begin{enumerate}
  \item If $s = 1$, then $d = 3$, $n \ge 5$, and $e_Z \ge 2$.
  \item In both cases of Proposition~\ref{prop:num-range},
  \begin{equation}
  \label{eq:linear-forms}
    \rho > \frac{r - 1}{n}, \qquad w(\ell) < 2 S_X \quad \text{for all } 0 \neq \ell \in H^0(X, H_X).
  \end{equation}
  \item In case~\textup{(ii)} of Proposition~\ref{prop:num-range}, $Z$ spans $\PP^5$, $e_Z \ge 2$, and $w(\ell) = 0$ for every $0 \neq \ell \in H^0(X, H_X)$.
\end{enumerate}
\end{proposition}

\begin{proof}
First suppose $(n, d) = (4, 3)$. Proposition~\ref{prop:num-range}(ii) gives $\lambda = 3$, $\rho = 3/5$, and $s \in \{2, 3\}$. Suppose $Z \subseteq T := X \cap (\ell = 0)$ for some nonzero linear form $\ell$. The Gauss morphism of $X$ is finite since it pulls back $\OO(1)$ to the ample line bundle $\OO_X(2)$, so $T$ has at most finitely many singular points. A reducible or nonreduced hypersurface of dimension three in $\PP^4$ would have a positive-dimensional singular locus, so $T$ is integral. By Bertini, $s - 1$ general hyperplanes cut out an integral curve $C \subseteq Z$ disjoint from $\Sing T$.

Since $T$ is smooth along $C$, the remark following Proposition~\ref{prop:dim-upper} applies with $u = 1$ and $\codim_T C = 2$ (so there are no excess normal variables): by~\eqref{eq:mean-normal}, $\gamma = 5/9$, giving asymptotic lower bound $9/5$ on the ring obtained by replacing $A$ with $\bar{A}$ in~\eqref{eq:T-Tbar}, and Lemmas~\ref{lem:finite-birat} and~\ref{lem:restrict} give the asymptotic lower bound $(4/3)(9/5) = 12/5$ on $T$ at $\eta_C$. As $C \subseteq c_X(w)$, we may apply~\eqref{eq:restrict-excess} to $T \subset X$ with $b = 4$, $e = 1$, and $\tau = 3/5$ (since $4\tau = 12/5$), obtaining
\[
  3 S_X = A_X(w) \ge 3 S_X + \frac{2}{5} w(\ell) > 3 S_X,
\]
a contradiction. Thus $Z$ spans $\PP^5$, and $e_Z \ge 2$ since a variety of degree one is linear and $s < 5$. Since restriction identifies ambient linear forms with $H^0(X, H_X)$, every nonzero section of $H_X$ has $w$-value zero. As $\rho = 3/5 > 1/2 = (r - 1)/n$, this proves~\textup{(ii)} and~\textup{(iii)} in this case, and~\textup{(i)} is vacuous.

We may now assume that Proposition~\ref{prop:num-range}(i) holds.

\textup{(i)} By~\eqref{eq:num-range}, $s = 1$ forces $d = 3$ and $n \ge 5$. If $e_Z = 1$, then $Z$ is a line; the polar quadrics $(\partial_\xi F)|_Z \in H^0(Z, \OO_Z(2))$ are base point free by smoothness, so their span has dimension $\ge 2$ and its projectivization in $\PP^2$ meets the conic of squares, contradicting Proposition~\ref{prop:proj}(ii).

\textup{(ii)} By~\eqref{eq:num-range}, $r > d \ge 3$, so $r \ge 4$. A general hyperplane through $p \in Z$ cuts out a smooth hypersurface $T_1 \subset X$ of index $r - 1 \ge 3$, so $\delta_{\OO(1)}(T_1) > r - 1$ by minimality of $n$. Applying~\eqref{eq:restrict-excess} at $p$ with $(r - 1)/n < \tau < \min\{1, \delta_{\OO(1)}(T_1)/n\}$ gives $\lambda \ge N\tau$, hence $\rho > (r - 1)/n$.

For $0 \neq \ell \in H^0(X, H_X)$, assume $Z \subset T := X \cap (\ell = 0)$ (otherwise $w(\ell) = 0$). Since the Gauss morphism of $X$ is finite (pulling back $\OO(1)$ to $D H_X$), $T$ has finitely many singular points and (as $\dim T \ge 4$) is integral. Choose $p \in Z \setminus \Sing T$. A general hyperplane through $p$ cuts out a smooth hypersurface $T' \subset T$ of index $r - 2 \ge 2$, with $\delta_{\OO(1)}(T') > r - 2$ by minimality of $n$. Pick $(r - 2)/(n - 1) < \tau < 1$ with $(n - 1)\tau < \delta_{\OO(1)}(T')$. Applying Lemma~\ref{lem:restrict} at $p$ to $T' \subset T$ and then~\eqref{eq:restrict-excess} to $T \subset X$ gives $r S_X \ge A_X(w) \ge N\tau S_X + (1 - \tau) w(\ell)$. Since $(r - N\tau)/(1 - \tau)$ strictly decreases and equals $2$ at $\tau = (r - 2)/(n - 1)$, we obtain $w(\ell) < 2 S_X$.
\end{proof}

\section{A critical lift to projective space}
\label{sec:lift}

Keep the setting of Section~\ref{sec:center}, with $R := \CC[x_1, \dots, x_q]$, $R^X = R/(F)$, and $P := \PP^{q-1}$.

For any divisorial valuation $v$ over $P$, put $S_P(v) := S_{\OO_P(1)}(v)$ and $h_F := v(F)$. Applying~\eqref{eq:restrict-excess} on $P$ along $F = 0$ with $b = N$, $e = d$, $\tau = \rho$ (or $\delta_{\OO_P(1)}(P) = q$ if $h_F = 0$) gives
\begin{equation}
\label{eq:Phi}
  \Phi(v) := A_P(v) - h_F - \rho\bigl(q S_P(v) - h_F/d\bigr) \ge 0.
\end{equation}

Normalize $w$ to have value group $\ZZ$, and write $D_\xi$ for differentiation along $\xi \in \CC^q$. Choose $\xi_0$ with $p_0 := (D_{\xi_0} F)|_Z \neq 0$, put $D_0 := D_{\xi_0}$, choose a linear form $y_0$ annihilating $\xi_0$ with $y_0|_Z \neq 0$, and complete to $y_0, y_1, \dots, y_{h_Z}$ restricting to a basis of $\CC[Z]_1$. For rational $a > 0$, define on homogeneous $g \in R$:
\[
  v_a(g) := \min_{j \ge 0} \bigl\{w\bigl((D_0^j g)|_X\bigr) + j a\bigr\}
\]
(with $w(0) = +\infty$). On $y_0 = 1$, translation $(x, u) \mapsto x + u\xi_0$ from $(X \cap \{y_0 \neq 0\}) \times \AAf^1$ to $\{y_0 \neq 0\} \subset P$ has invertible differential at $\eta_Z \times \{0\}$, and $v_a$ is the restriction of the $(1, a)$-Gauss extension of $w$ on $\CC(X)(u)$. By Lemma~\ref{lem:lord-restrict}, $v_a$ is divisorial with
\begin{equation}
\label{eq:va-discrep}
  v_a(F) = a, \qquad A_P(v_a) = A_X(w) + a.
\end{equation}

Call $a \in \QQ_{>0}$ \emph{admissible} if every nonzero homogeneous element of $R^X$ lifts in the same degree to $R$ with $v_a(g) = w(g|_X)$. Fixing nonzero bihomogeneous algebra generators $H_i \in B_{m_i, \beta_i}$ of $B$, successive cancellation in each ordinary degree shows that $a$ is admissible if and only if each $H_i$ admits a lift $g_i \in R_{m_i}$ with $\inval_w(g_i|_X) = H_i$ and $v_a(g_i) = \beta_i$. For admissible $a$, put $G_a := \gr_{v_a} R$ and $f := \inval_{v_a} F$. With $\beta = v_a(g)$, the Taylor map on initial forms is
\[
  \inval_{v_a} g \longmapsto \sum_{\substack{j \ge 0 \\ w((D_0^j g)|_X) + ja = \beta}} \inval_w\bigl((D_0^j g)|_X\bigr) \frac{u^j}{j!}.
\]
For representatives of value at least $\beta$, the displayed weight-$\beta$ component vanishes exactly when the value is strictly greater than $\beta$, since distinct powers of $u$ are linearly independent over $B$; this gives an injection on each graded piece, and the Taylor product rule makes it multiplicative. Thus we obtain an embedding
\begin{equation}
\label{eq:Ga-embed}
  G_a \hookrightarrow B[u], \qquad f = p_0 u, \qquad G_a / (f) = B,
\end{equation}
where $u$ has bidegree $(1, a)$. Indeed, for admissible $a$, evaluation at $u = 0$ maps $(G_a)_m$ onto $B_m$; its kernel has dimension $\dim R_{m-d}$ and contains $f(G_a)_{m-d}$, which has the same dimension since $G_a$ is a domain, so the kernel is $(f)$. Filtering $(G_a)_m$ by powers of $f$, the total weight of $(G_a)_m$ is
\[
  \sum_{0 \le j \le m/d} b_{r_j} \bigl(r_j S_{r_j, H_X}(w) + ja\bigr), \qquad r_j := m - jd, \quad b_i := \dim R_i^X,
\]
where the first summand in parentheses is zero if $r_j = 0$. Since $b_i \sim d i^n / n!$, the averages of $r_j/m$ and $j/m$ with weights $b_{r_j}$ tend to $N/q$ and $1/(dq)$, respectively, giving
\begin{equation}
\label{eq:va-S}
  q S_P(v_a) = N S_X + \frac{a}{d}, \qquad \Phi(v_a) = 0,
\end{equation}
and $A_P(v_a) \ge q S_P(v_a)$ implies $a \ge d(N - \lambda) S_X / D \ge d S_X > 0$.

\begin{proposition}
\label{prop:critical-lift}
The admissible parameters form a closed rational ray $[a_*, \infty) \cap \QQ$ with $a_* \ge d S_X > 0$. Setting $a := a_*$, $v := v_a$, $G := G_a$, and $w_{\max} := \max_{\ell \neq 0} v(\ell)$, we have
\begin{equation}
\label{eq:G-neq-Bf}
  G \neq B[f] \qquad \text{inside } B[u].
\end{equation}
Moreover, $v(\ell) = w(\ell|_X)$ for all $0 \neq \ell \in R_1$, $w_{\max} < 2 S_X$, and
\begin{equation}
\label{eq:ambient-gap}
  0 \le A_P(v) - q S_P(v) = \frac{D}{d} a - (N - \lambda) S_X \le \frac{D}{d}(a - d S_X).
\end{equation}
\end{proposition}

\begin{proof}
For each $i$, let $\mathcal{L}_i := \{g \in R_{m_i} \mid \inval_w(g|_X) = H_i\}$ and
\[
  c_i(g) := \max\Bigl(\{0\} \cup \Bigl\{\frac{\beta_i - w((D_0^j g)|_X)}{j} \;\Big|\; 1 \le j \le m_i,\ (D_0^j g)|_X \neq 0\Bigr\}\Bigr).
\]
Then $v_a(g) = \beta_i \iff a \ge c_i(g)$. By finite dimensionality, $c_i(\mathcal{L}_i)$ is finite and rational, so $a_* := \max_i \min_{g \in \mathcal{L}_i} c_i(g) \in \QQ$ is attained, and $a > 0$ is admissible iff $a \ge a_*$; hence $a_* \ge d S_X > 0$ is admissible. If $G = B[f]$, lifting each $H_i \in B \subset G$ to $g_i \in R_{m_i}$ would give $c_i(g_i) < a_*$ for all $i$, contradicting the definition of $a_*$. Finally, $w(\ell|_X) < 2 S_X < d S_X \le a_*$ by~\eqref{eq:linear-forms}, so $v(\ell) = w(\ell|_X)$ (with $w_{\max} = 0$ in case~\textup{(ii)} of Proposition~\ref{prop:num-range} by Proposition~\ref{prop:linear-forms}(iii)), and~\eqref{eq:va-discrep},~\eqref{eq:va-S}, and $\lambda \le r$ give~\eqref{eq:ambient-gap}.
\end{proof}

Write $M_b := \dim R_b = \binom{b + q - 1}{q - 1}$.

\begin{lemma}
\label{lem:taylor-filt}
For each $b \ge 0$, let $\omega_b$ be the weight of a finite real filtration on $R_b$ with $\omega_b(0) = +\infty$. Fix $\xi \in \CC^q$ and set $L_m(g) := \sum_{j=0}^m z^j D_\xi^j g / j!$ and $W_m(\sigma) := \max_{\mathcal{B}} \sum_{g \in \mathcal{B}} \min_{0 \le j \le m} \{\omega_{m-j}(D_\xi^j g) + j\sigma\}$. For any real $\sigma' \ge \sigma$,
\begin{equation}
\label{eq:taylor-filt}
  0 \le W_m(\sigma') - W_m(\sigma) \le (\sigma' - \sigma)\frac{m M_m}{q}.
\end{equation}
\end{lemma}

\begin{proof}
Fix ordered adapted bases $\{e_{b,h}\}$ of $R_b$ with weights $\omega_{b,h}$. Order the target rows $z^j e_{m-j,h}$ of $L_m$ lexicographically by $(\gamma_{j,h}(\sigma), j, h)$, where $\gamma_{j,h}(\sigma) := \omega_{m-j,h} + j\sigma$, and let $I_m(\sigma)$ consist of rows occurring as the first nonzero row of some $L_m(g)$. Since the $j = 0$ block is the identity, $I_m(\sigma)$ is a nonsingular $M_m \times M_m$ row minor, and
\begin{equation}
\label{eq:Wm-minor}
  W_m(\sigma) = \sum_{(j,h) \in I_m(\sigma)} \gamma_{j,h}(\sigma) = \min_I \sum_{(j,h) \in I} \gamma_{j,h}(\sigma)
\end{equation}
over all nonsingular maximal row minors $I$ (for any basis and minor, a nonzero determinant term matches each basis vector to a distinct nonzero row). For $1 \le i \le m$, $\partial_z^i L_m(g) = L_{m-i}(D_\xi^i g)$ drops rows with $j < i$ and shifts every surviving key by $(-i\sigma, -i, 0)$, giving an injection $\{(j, h) \in I_m(\sigma) \mid j \ge i\} \hookrightarrow I_{m-i}(\sigma)$. Summing over $i = 1, \dots, m$ yields $\sum_{I_m(\sigma)} j \le \sum_{i=1}^m M_{m-i} = \binom{m + q - 1}{q} = m M_m / q$. Testing $W_m(\sigma')$ on $I_m(\sigma)$ via~\eqref{eq:Wm-minor} gives~\eqref{eq:taylor-filt}.
\end{proof}

For $0 \neq \xi \in \CC^q$, put $T_\xi := \sup_{g \in R,\, D_\xi g \neq 0} \{v(g) - v(D_\xi g)\}$.

\begin{lemma}
\label{lem:T-xi}
For the critical lift $v = v_{a_*}$, we have $T_\xi \le a$ for every $0 \neq \xi \in \CC^q$.
\end{lemma}

\begin{proof}
Extend $v$ homogeneously to $\CC(x_1, \dots, x_q)$ and rescale all values (including $a$ and $T_\xi$) so that $v$ has value group $\ZZ$. Since $J^{-1}\xi = (D_\xi t / t, D_\xi u_2, \dots, D_\xi u_{q-1}, D_\xi h / h)^{\mathsf{T}}$ with $h = x_1$, pairing with logarithmic differentials and using the quotient rule gives
\begin{equation}
\label{eq:T-xi-J}
  T_\xi = -\min_{1 \le j \le q} \ord_t\bigl((J^{-1}\xi)_j\bigr).
\end{equation}

Suppose $T := T_\xi > a$. Pick rational $0 < \eta < T - a$ and put $\sigma := T - \eta > a$. Let $\mu$ be the Gauss extension of $v$ to $M := \CC(x_1, \dots, x_q, y)$ with $\mu(y) = \sigma$. Put $x' := x + y\xi$ and restrict $\mu$ to $E := \CC(x'_1, \dots, x'_q)$, giving $v'_\eta(g) = \min_{j \ge 0} \{v(D_\xi^j g) + j\sigma\}$ on $R$. Then $v'_\eta(F) = a$, $v'_\eta(x_1) = 0$, and $v'_\eta(x_i) \ge 0$. Set $E_0 := \CC(x'_i/x'_1 \mid i > 1)$. For the homogeneous decomposition $g = \sum_i g_i$, the Gauss rule and the homogeneity of $v$ give $v'_\eta(g) = \min_{i,j}\{v(D_\xi^j g_i) + j\sigma\} = \min_i v'_\eta(g_i)$, so $v'_\eta$ is the weight-zero Gauss extension from $E_0$. Since $v'_\eta(F(x')/(x'_1)^d) = a > 0$, the restriction to $E_0$ is nontrivial, and Lemma~\ref{lem:lord-restrict} implies that it is divisorial.

In the logarithmic basis of Section~\ref{sec:det} enlarged by $\mathrm{d}\log y$, the differentials $\mathrm{d}x'_i$ have matrix $[J \mid y\xi]$. By Cramer's rule and~\eqref{eq:T-xi-J}, the minimum $\mu$-value of its $q \times q$ minors is $A_P(v) + \min(0, \sigma - T) = A_P(v) - \eta$, so Lemma~\ref{lem:lord-restrict} gives $A_P(v'_\eta) = A_P(v) - \eta$. Applying Lemma~\ref{lem:taylor-filt} with $\omega_b = v|_{R_b}$ to $\sigma$ and $\sigma' = T$ (where $W_m(T)$ computes $v$ and $W_m(\sigma)$ computes $v'_\eta$) and letting $m \to \infty$ gives $q S_P(v'_\eta) \ge q S_P(v) - \eta$. With $v'_\eta(F) = a$ and $\Phi(v) = 0$, this yields $\Phi(v'_\eta) \le -(1 - \rho)\eta < 0$, contradicting~\eqref{eq:Phi}.
\end{proof}

By Lemma~\ref{lem:T-xi}, each $D_\xi$ induces a derivation $\partial_\xi$ of $G$ of bidegree $(-1, -a)$, linear in $\xi$ and pairwise commuting. Since $v(\ell) < a$ for every $\ell \in R_1$, every $\partial_\xi$ kills $\inval_v \ell$. Moreover,
\begin{equation}
\label{eq:der-f-u}
  \partial_\xi f = p_\xi(y) := (D_\xi F)|_Z, \qquad \partial_{\xi_0} = \partial_u,
\end{equation}
and the $p_\xi \in \CC[Z]_D$ have no common zero on $Z$ by smoothness of $X$.

\begin{proposition}
\label{prop:derivation-rank}
Let $k := \rk_{\Frac G}\{\partial_\xi \mid \xi \in \CC^q\}$. Then $k \ge 1$. In the integer normalization of $v$, $V_a := t^a J^{-1}$ is integral and $\rk(V_a \bmod t) = k$. In the original scale of $w$,
\begin{equation}
\label{eq:bj-lower}
  b_j \ge a - w_{\max} \qquad (1 \le j \le k).
\end{equation}
\end{proposition}

\begin{proof}
Since $\partial_{\xi_0} f = p_0 \neq 0$, $k \ge 1$. In the integer normalization of~\eqref{eq:T-xi-J}, $V_a = t^a J^{-1}$ is integral by Lemma~\ref{lem:T-xi}. Pick $\Xi = [\xi_1 \cdots \xi_k]$ with $\partial_{\xi_1}, \dots, \partial_{\xi_k}$ independent over $\Frac G$, and bihomogeneous $H_i = \inval_v g_i \in G$ ($\beta_i = v(g_i)$) such that $(\partial_{\xi_j} H_i)$ is nonsingular. Let $L$ be the integral $k \times q$ matrix whose $i$-th row gives $t^{-\beta_i}\mathrm{d}g_i$ in the logarithmic basis; then $\bar{L}\bar{V}_a\Xi = (\overline{t^{a-\beta_i} D_{\xi_j} g_i})_{ij}$ in the residue field $\kappa$ of the affine valuation. Under the injection $G \hookrightarrow \kappa[\Theta, \Theta^{-1}]$, $\inval_v g \mapsto \overline{t^{-\beta} g}\,\Theta^\beta$, the evaluation matrix becomes $\diag(\Theta^{\beta_i - a})\bar{L}\bar{V}_a\Xi$, so $\rk \bar{V}_a \ge k$; Corollary~\ref{cor:smith-lower} and rescaling yield~\eqref{eq:bj-lower}. Conversely, $\Frac G = \kappa(\Theta)$ with $\partial_\xi(\inval_v g) = \Theta^{\beta - a}\overline{t^{a-\beta} D_\xi g}$; evaluating the $q$ coordinate derivations on the initial forms of $t, u_2, \dots, u_{q-1}, h$ gives $\diag(\Theta^{1-a}, \Theta^{-a}, \dots, \Theta^{-a}, \bar{h}\Theta^{-a})\bar{V}_a$, proving $\rk \bar{V}_a \le k$.
\end{proof}

\section{A lower bound on the rank of the critical derivations}
\label{sec:rank}

\begin{proposition}
\label{prop:rank-lower}
Under the hypotheses of Sections~\ref{sec:center} and~\ref{sec:lift}, we have $k \ge 2$, and $k \ge 3$ if $d \ge 7$.
\end{proposition}

\subsection{The weight-zero linear system and jets at a general fiber}
\label{subsec:wt0-jets}

On $Y = \Proj B$ (with $H$ from Proposition~\ref{prop:special-fiber}), the weight-zero sections $y_0, \dots, y_{h_Z} \in B_1$ define a dominant rational map $Y \dashrightarrow Z$. Resolving the base ideal of all degree-$m_0$ products (for divisible $m_0$ with $m_0 H$ Cartier) and dividing by $m_0$ gives a smooth model $\pi \colon U \to Y$, a morphism $\psi \colon U \to Z$, and $P_H := \pi^* H \simQ M + E$ with $M := \psi^* \OO_Z(1)$ and $E \ge 0$. Let $c$ be the minimum codimension of a component of the base locus on $Y$ (nonempty since $\dim Z < n$), and put $\alpha_j := P_H^{n-j} M^j / d$ ($0 \le j \le s$).

\begin{lemma}
\label{lem:alpha-j}
The sequence $\alpha_0, \dots, \alpha_s$ is log concave and satisfies
\begin{equation}
\label{eq:alpha-j}
  \alpha_j = 1 \quad (j < c,\ j \le s), \qquad 1 = \alpha_0 \ge \alpha_1 \ge \dots \ge \alpha_s > 0, \qquad \rho \sum_{j=0}^s \alpha_j \le c.
\end{equation}
\end{lemma}

\begin{proof}
We have $\alpha_{j-1} - \alpha_j = E P_H^{n-j} M^{j-1}/d \ge 0$, which vanishes for $j < c$ since $\dim \pi(E) \le n - c < n - j$; $\alpha_s > 0$ by dominance of $\psi$, and log concavity follows from Khovanskii--Teissier.

For any prime divisor $F'$ over $Y$ with $e' := \ord_{F'} E$, $P_H - t e' F'$ dominates the nef class $(1 - t)P_H + t M$ ($0 \le t \le 1$) and $M^{s+1} = 0$, so Proposition~\ref{prop:special-fiber} gives
\[
  A_Y(F') \ge \lambda S_H(F') \ge \lambda e' \int_0^1 \frac{((1 - t)P_H + t M)^n}{d}\,\mathrm{d}t = \rho e' \sum_{j=0}^s \alpha_j.
\]
Near the generic point of a codimension-$c$ base component, take a connected component of the local index cover of minimal Cartier index making $H$ Cartier; it is quasi-\'etale, preserving klt singularities and the normalized lct lower bound by Lemma~\ref{lem:lord-restrict}. Upstairs, the local ring $A$ has dimension $c$, and $y_0, \dots, y_{h_Z}$ generate an $\frakm_A$-primary ideal $\frakb$ whose $m_0$-th power pulls back the product base ideal. On a log resolution $\varphi \colon W' \to \Spec A$ with $\frakb \OO_{W'} = \OO_{W'}(-F_0)$, $c$ general combinations $g_1, \dots, g_c$ generate $\OO_{W'}(-F_0)$ (since the closed fiber has dimension $\le c - 1$). Twisting their exact Koszul complex ending in $\OO_{W'}$ by $L_0 - c F_0$ ($L_0 := \lceil K_{W'} - \varphi^* K_A \rceil$) yields terms $\OO_{W'}(L_0 - j F_0)$ ($0 \le j \le c$) whose higher direct images vanish by~\cite[Theorem~A(i)]{Mur25}. Pushing forward gives $\mathcal{J}(\frakb^c) = (g_1, \dots, g_c)\mathcal{J}(\frakb^{c-1}) \subseteq \frakb \neq A$, so $\lct(A; \frakb) \le c$, proving~\eqref{eq:alpha-j}.
\end{proof}

Let $T$ be a general fiber of $\psi \colon U \to Z$ (smooth of codimension $s$, trivial conormal bundle, every component generically in the isomorphism locus of $\pi$, and $P_H^{n-s} \cdot T = d\alpha_s / e_Z$). Blowing up one component of $T$ gives log discrepancy $s$ over $Y$, so the filtration of $H^0(U, m P_H)$ by $\min$-order along $T$ has asymptotic mean at most $s/\lambda$. Bounding the restriction to $\OO_U/\mathcal{I}_T^j$ by $\binom{s + j - 1}{s} h^0(T, m P_H|_T)$, setting $j = \lceil mt \rceil$, and integrating via Fatou's lemma yields $s/\lambda \ge \int_0^\infty (1 - \binom{n}{s}\frac{\alpha_s}{e_Z} t^s)_+ \mathrm{d}t = \frac{s}{s + 1}(\binom{n}{s}\frac{\alpha_s}{e_Z})^{-1/s}$, hence
\begin{equation}
\label{eq:alpha-s-lower}
  \alpha_s \ge e_Z \frac{(\lambda/(s + 1))^s}{\binom{n}{s}} \ge e_Z s!\biggl(\frac{\rho}{s + 1}\biggr)^s.
\end{equation}

\begin{lemma}
\label{lem:c-ge-2}
We have $c \ge 2$.
\end{lemma}

\begin{proof}
Suppose $c = 1$. First assume $(n, d) = (4, 3)$. By Propositions~\ref{prop:num-range}(ii) and~\ref{prop:linear-forms}(iii), we have $\lambda = 3$, $\rho = 3/5$, $s \in \{2, 3\}$, and $e_Z \ge 2$. The first inequality in~\eqref{eq:alpha-s-lower} gives
\[
  \alpha_s \ge \frac{e_Z}{\binom{4}{s}}\biggl(\frac{3}{s + 1}\biggr)^s
  \ge \begin{cases}
    1/3 & \text{if } s = 2, \\
    27/128 & \text{if } s = 3.
  \end{cases}
\]
Thus $\alpha_s > 2^{-s}$. Since $\alpha_0 = 1$, log concavity gives $\alpha_j \ge \alpha_s^{j/s} > 2^{-j}$ for $1 \le j \le s$, so $\alpha_1 + \alpha_2 > 3/4$. On the other hand,~\eqref{eq:alpha-j} gives
\[
  \alpha_1 + \alpha_2 \le \sum_{j=1}^s \alpha_j \le \rho^{-1} - 1 = 2/3,
\]
a contradiction.

In the remaining case, Proposition~\ref{prop:num-range}(i) applies. By~\eqref{eq:alpha-j} and~\eqref{eq:num-range}, $\sum_{j=1}^s \alpha_j \le b := \rho^{-1} - 1 < \frac{D}{ds} \le \frac{s + 1}{s(s + 2)}$. If $s = 1$, then $d = 3$, $n \ge 5$, $e_Z \ge 2$ (Proposition~\ref{prop:linear-forms}(i)), and $b < 2/3$, whereas~\eqref{eq:alpha-s-lower} and~\eqref{eq:linear-forms} give $\alpha_1 \ge \lambda/n > (1 + 1/n)(1 - 2/n) \ge 18/25 > 2/3$, contradiction. For $s \ge 2$, put $z := (s!)^{1/s}\rho/(s + 1)$; log concavity gives $\alpha_j \ge z^j$. If $s = 2$, $b < 3/8$ and $\rho > 8/11$, so $z > 1/3$ and $\alpha_1 + \alpha_2 > 4/9 > 3/8$. If $s \ge 3$, $(s!)^{1/s} \ge 6^{1/3} > 16/9 \ge (1 + 1/s)^2$ and $\rho > s/(s + 1)$, so $\alpha_1 \ge z > 1/s > b$, contradiction.
\end{proof}

\begin{proposition}
\label{prop:rank-ge-2}
In the setting above, $c \ge 2$ and~\eqref{eq:G-neq-Bf} imply $k \ge 2$.
\end{proposition}

\begin{proof}
If $k = 1$, then $\partial_\xi = (p_\xi / p_0)\partial_u$ by~\eqref{eq:der-f-u}. Writing any $g \in G \subset B[u]$ as $g = \sum_j b'_j f^j$ ($b'_j \in \Frac B$), we get $(\partial_\xi^j g)|_{u=0}/j! = p_\xi^j b'_j \in B$ for all $\xi$. Because the $p_\xi$ have no common zero on $Z$, their common zero set on $Y$ is the base locus of $y_0, \dots, y_{h_Z}$, which has codimension $c \ge 2$; hence they share no height-one prime in $B$. By normality of $B$ (Proposition~\ref{prop:special-fiber}), every $b'_j \in B$, so $G = B[f]$ by Hilbert functions, contradicting~\eqref{eq:G-neq-Bf}.
\end{proof}

\subsection{Weil divisors, locally nilpotent derivations, and rank two}
\label{subsec:lnd-rank2}

Proposition~\ref{prop:rank-ge-2} gives the required rank bound for $3 \le d \le 6$. To treat $d \ge 7$, we shall exclude rank two using the following two lemmas. For an integral Weil divisor $J$ on $Y$, write $\deg_H J := (J \cdot H^{n-1})/d$.

\begin{lemma}
\label{lem:weil-h0}
Let $Y$ be normal, projective, and Cohen--Macaulay of dimension $n \ge 1$, with $H$ ample $\QQ$-Cartier and $H^n = d$. For any integral Weil divisor $J$ with $z := \deg_H J$, $h^0(Y, J) = 0$ if $z < 0$, and $h^0(Y, J) \le d z^n / n! + O((1 + z)^{n-1})$ for $z \ge 0$, uniformly in $J$.
\end{lemma}

\begin{proof}
The cases $z < 0$ and $n = 1$ ($h^0 \le dz + 1$) are immediate. For $n \ge 2$, fix a very ample Cartier multiple $b_0 H$ and a general member $T_0 \in |b_0 H|$; $T_0$ is integral, Cohen--Macaulay, and normal by Serre's criterion. Restricting $\OO_{Y_{\mathrm{reg}}}(J)$ to $T_0 \cap Y_{\mathrm{reg}}$ and taking its reflexive extension $\OO_{T_0}(J_T)$ gives $0 \to H^0(Y, J - T_0) \to H^0(Y, J) \to H^0(T_0, J_T)$ with $\deg_{H|_{T_0}}(J_T) = z$. Iterating along $J - i T_0$ gives $h^0(Y, J) \le \sum_{i=0}^{\lfloor z/b_0 \rfloor} h^0(T_0, J_T - i b_0 H|_{T_0})$, and induction on $n$ concludes.
\end{proof}

\begin{lemma}
\label{lem:lnd-orbit}
Let $Y, H, B$ be as in Proposition~\ref{prop:special-fiber} with $\lambda \le r$ and $\lambda/N > (r - 1)/n$. Let $\zeta$ be a nonzero locally nilpotent derivation of $B$, homogeneous of ordinary degree $p \ge 0$, killing a nonzero $h \in B_1$. If $C$ is an effective integral Weil divisor with $\zeta(B_m) \subset H^0(Y, (m + p)H - C)$ for all $m \ge 0$, then $\deg_H C < p + 1$.
\end{lemma}

\begin{proof}
Suppose $\deg_H C \ge p + 1$. Fix a component $E$ of $C$ of multiplicity $b \ge 1$ and let $\nu$ be the valuation of the homogeneous prime divisor over $E$ on $\Spec B$ (evaluating homogeneous sections by order along $E$). Then $\nu(\zeta g) \ge b$ for all $g \in \OO_\nu$. For a uniformizer $t$ of $\OO_\nu$, if $\nu(\zeta t) = b$ then $\nu(\zeta(t^l u)) = l + b - 1 \ge l \ge 1$ for every $l \ge 1$ and $u \in \OO_\nu^\times$, contradicting local nilpotence on any section vanishing along $E$. Hence $\nu(\zeta t) \ge b + 1$, so $\nu(\zeta g) \ge \nu(g) + b$ on $\OO_\nu$, and iterating over all components gives
\[
  \zeta^j(B_m) \subset H^0\bigl(Y, (m + jp)H - jC\bigr) \qquad (j \ge 1).
\]
As $\deg_H((m + jp)H - jC) \le m - j$ and $Y$ is Cohen--Macaulay, Lemma~\ref{lem:weil-h0} yields $\zeta^j|_{B_m} = 0$ for $j > m$ and
\begin{equation}
\label{eq:rk-zeta-j}
  \limsup_{m \to \infty} \frac{\sum_{j \ge 1} \rk(\zeta^j|_{B_m})}{m \dim B_m} \le \frac{1}{N}.
\end{equation}

Represent $H$ by $\Div(h)$. On $Y_h := Y \setminus \Supp H = \Spec \mathcal{A}$ ($\mathcal{A} := (B[h^{-1}])_0$), set $\partial := h^{-p}\zeta|_{\mathcal{A}}$. For homogeneous $g \in B_m$, the equality $\zeta(h) = 0$ gives
\[
  \partial^j(g/h^m) = h^{-m - jp} \zeta^j(g).
\]
Thus $\partial$ is locally nilpotent on $\mathcal{A}$ and is nonzero, since some homogeneous $g$ satisfies $\zeta(g) \neq 0$. Putting $K := \Frac(\ker\partial)$ and $z_0 := b'/\partial b'$ (with $\partial b' \neq 0, \partial^2 b' = 0$) gives $\mathcal{A} \subset K[z_0]$, $\CC(Y) = K(z_0)$, $\partial z_0 = 1$, with $K$ finitely generated of transcendence degree $n - 1$.

Let $v := \ord_{z_0 = \infty}$ on $K(z_0)$ (divisorial over $Y$). Choose a top form $\omega_Y$ with $\Div_Y \omega_Y = -rH$, regular and nowhere vanishing on $U_0 := (Y_h)_{\mathrm{reg}}$. The $\GG_a$-action $\exp(s\partial)$ preserves $U_0$; the ratio of the pulled-back and original frames on $\AAf^1 \times U_0$ is a polynomial unit in $s$ equal to $1$ at $s = 0$, hence identically $1$. Writing $\omega_Y = R(z_0)\,\mathrm{d}z_0 \wedge \omega_K^0$ gives $R \in K$, so $\omega_Y = \mathrm{d}z_0 \wedge \omega_K = -x_\infty^{-2}\mathrm{d}x_\infty \wedge \omega_K$ ($x_\infty := 1/z_0$) has $\lord_v(\omega_Y) = -1$. With $\tau := v(H)$,~\eqref{eq:log-discrep-lord} yields $A_Y(v) = r\tau - 1$.

For $0 \neq g \in B_m$, $v(g) = m\tau - \max\{j \mid \zeta^j g \neq 0\} \ge m(\tau - 1)$. Since $mH$ is base point free for divisible $m$, some section has $v(g) = 0$, so $\tau \le 1$. Adapting a basis of $B_m$ to $\ker(\zeta^j|_{B_m})$ and using~\eqref{eq:rk-zeta-j} yields $S_H(v) \ge \tau - 1/N$. Then $\delta_H(Y) = \lambda \le r$ gives $r - \lambda \ge (r - \lambda)\tau \ge 1 - \lambda/N$, contradicting $n\lambda/N > r - 1$.
\end{proof}

\begin{proposition}
\label{prop:no-rank-2}
In the setting of Proposition~\ref{prop:rank-lower}, if $d \ge 7$, then $k \ge 3$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:c-ge-2} and Proposition~\ref{prop:rank-ge-2} we have $c \ge 2$ and $k \ge 2$. Suppose $k = 2$. Since $d \ge 7$, Proposition~\ref{prop:num-range}(i) applies; in particular, $n \ge 5$ and $s \ge d - 2 \ge 5$. Put $R' := G[p_0^{-1}] \subset B[p_0^{-1}][u]$ in~\eqref{eq:Ga-embed}. Then $u = f/p_0 \in R'$ and $\partial_u R' \subset R'$ since $\partial_u p_0 = 0$. For $g \in R'$,
\[
  g|_{u=0} = \sum_{j \ge 0} \frac{(-u)^j}{j!} \partial_u^j g \in R',
\]
where the sum is finite because $g$ is polynomial in $u$. By~\eqref{eq:Ga-embed}, the image of evaluation is $B[p_0^{-1}]$, so $R' = B[p_0^{-1}][u]$. As each $\partial_\xi$ commutes with $\partial_u$, its values on the coefficient algebra $B[p_0^{-1}]$ and on $u$ are independent of $u$. The rank can therefore be computed over $\Frac B$ after evaluation at $u = 0$. Since the derivations kill $p_0$, localizing the source at $p_0$ does not change this rank, so the reduced maps $G \to B$, $g \mapsto (\partial_\xi g) \bmod f$ have rank $2$ over $\Frac B$.

Lifts of finitely many bihomogeneous algebra generators of $B = G/(f)$, together with $f$, generate $G$: after subtracting a polynomial in the lifts, a homogeneous element of degree $m$ lies in $f G_{m-d}$, and induction on $m$ applies. Let $\Gr_{\mathrm{quot}}(2, V)$ denote the Grassmannian of two-dimensional quotients of $V := \CC^q$. Evaluating on finitely many positive-degree homogeneous generators $g_i$ of $G$ and dividing by $y_0^{\deg(g_i)-1}$ defines a rational map $Y \dashrightarrow \Gr_{\mathrm{quot}}(2, V)$. Passing to a common smooth resolution $\pi \colon U \to Y$ with Section~\ref{subsec:wt0-jets} gives a globally generated rank-$2$ quotient bundle $V \otimes \OO_U \twoheadrightarrow Q$. Set $U^\circ := \pi^{-1}(Y_{\mathrm{Cartier}(H)})$. For any $\tilde{g} \in G_m$ ($m \ge 1$), $\eta \mapsto (\partial_\eta \tilde{g}) \bmod f$ factors on $U^\circ$ via $L_{\tilde{g}} \colon Q|_{U^\circ} \to \OO_{U^\circ}((m - 1)P_H)$; taking $\tilde{g} = f$ yields on $U^\circ$
\begin{equation}
\label{eq:Pf-map}
  V \otimes \OO_{U^\circ} \twoheadrightarrow Q|_{U^\circ} \xrightarrow{\;P_f\;} \OO_{U^\circ}(D P_H),
\end{equation}
where $P_f$ is surjective away from the preimage of the base locus of $y_0, \dots, y_{h_Z}$.

Pick $\xi \in V$ so $\partial_{\xi_0}, \partial_\xi$ have independent reductions modulo $f$, with global sections $q_0, q_\xi \in H^0(U, Q)$, and set $C := \pi_* \Div(q_0 \wedge q_\xi)$ and $\Delta_Q := \deg_H C = c_1(Q) P_H^{n-1}/d$. Since $\partial_{\xi_0}, \partial_\xi$ have independent reductions modulo $f$ and $p_0 \neq 0$, the combination $\zeta := p_0 \partial_\xi - p_\xi \partial_{\xi_0}$ has nonzero reduction modulo $f$; moreover, $\zeta(f) = 0$, and because every $\partial_\eta$ lowers ordinary degree by $1$ and kills $p_0, p_\xi$, iterating gives $\zeta^j(G_m) = 0$ for $j > m$. Thus $\zeta$ descends to a nonzero locally nilpotent derivation of $B$ of degree $p = D - 1$ killing $y_0 \in B_1$. On $U^\circ$ (which contains the generic point of the strict transform of every prime divisor of $Y$), lifting $g \in B_m$ ($m \ge 1$) to $\tilde{g} \in G_m$ gives $\pi^* \zeta(g) = (P_f \wedge L_{\tilde{g}})(q_0 \wedge q_\xi)$, so $\zeta(B_m) \subset H^0(Y, (m + p)H - C)$. Lemma~\ref{lem:lnd-orbit} and~\eqref{eq:linear-forms} yield
\begin{equation}
\label{eq:DeltaQ-lt-D}
  \Delta_Q < D.
\end{equation}

Suppose $c > 2$. Away from the base locus, some pure power $y_i^b$ is nonvanishing, so $H$ is Cartier there. Since $n \ge 5$, choosing $m$ sufficiently divisible so that $|mH|$ is very ample and pulling back $n - 2$ general members cuts out a smooth surface $S \subset U^\circ$ of class $(m P_H)^{n-2}$ avoiding the base locus. Restricting~\eqref{eq:Pf-map} to $S$ gives $0 \to L \to Q|_S \to \OO_S(D P_H) \to 0$ with $c_1(L) = (c_1(Q) - D P_H)|_S$, so Whitney's formula yields $\deg c_2(Q|_S) = m^{n-2} d D (\Delta_Q - D) < 0$ by~\eqref{eq:DeltaQ-lt-D}. This contradicts global generation of $Q|_S$, which forces $\deg c_2(Q|_S) \ge 0$. Thus $c = 2$.

We have proved that $c = 2$. Hence $\alpha_0 = \alpha_1 = 1$, and~\eqref{eq:num-range} (with $s \ge 5$) gives $b := \rho^{-1} - 1 < \frac{s+1}{s(s+2)} \le \frac{6}{35}$ and $\rho > \frac{35}{41}$. Setting $x := (s!(\rho/(s+1))^s)^{1/(s-1)}$, log concavity and~\eqref{eq:alpha-s-lower} give $\alpha_{1+i} \ge x^i$ ($1 \le i \le s - 1$), so~\eqref{eq:alpha-j} yields $x + \dots + x^{s-1} \le 2b < 12/35$. Since $120(35/246)^5 > (2/7)^4$ (as $15 \cdot 35^5 \cdot 7^4 > 2 \cdot 246^5$) and the consecutive ratio $\frac{35}{41}(\frac{s+1}{s+2})^{s+1} > \frac{35}{41e} > \frac{2}{7}$, we have $x > 2/7$ for all $s \ge 5$, whence $x + x^2 > 18/49 > 12/35$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank-lower}]
Lemma~\ref{lem:c-ge-2} and Proposition~\ref{prop:rank-ge-2} give $k \ge 2$ in all cases. For $d \ge 7$, Proposition~\ref{prop:no-rank-2} strengthens this to $k \ge 3$.
\end{proof}

\section{Proof of the main theorem}
\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $d \ge 3$ and suppose for contradiction that $X \subset \PP^{n+1}$ is a counterexample of least dimension for this degree. Retain the notation of Section~\ref{sec:center}, let $v = v_{a_*}$ be the critical lift, and put $a := a_*$. By Propositions~\ref{prop:num-range},~\ref{prop:linear-forms},~\ref{prop:critical-lift},~\ref{prop:derivation-rank}, and~\ref{prop:rank-lower}, we have $q \ge 6$, $w_{\max} < 2 S_X < d S_X \le a$, and
\[
  A_P(v) - q S_P(v) \le \frac{d - 1}{d}(a - d S_X), \qquad b_j \ge a - w_{\max} \quad (1 \le j \le k).
\]
Take $l := 3$ for $3 \le d \le 6$ and $l := 4$ for $d \ge 7$. Then $l \le q$, $k \ge l - 1$, and $\frakh_l - 1 \ge (d - 1)/d$, since $\frakh_3 - 1 = 5/6$ and $\frakh_4 - 1 = 13/12$. Applying Theorem~\ref{thm:det-asymp} gives
\begin{align*}
  A_P(v) - q S_P(v) &\ge \frac{\frakh_l - 1}{l - 1} \sum_{j=1}^{l-1} b_j \ge (\frakh_l - 1)(a - w_{\max}) \\
  &\ge \frac{d - 1}{d}(a - w_{\max}) > \frac{d - 1}{d}(a - d S_X) \ge A_P(v) - q S_P(v),
\end{align*}
a contradiction. Thus $\delta_{H_X}(X) > n + 2 - d$, and Theorem~\ref{thm:inputs}(i) gives uniform K-stability.
\end{proof}

\begin{remark}
\label{rem:remarks}
\begin{enumerate}
  \item \emph{Degree two.} On the smooth quadric $x_0 z = \sum_{i=1}^n x_i^2$, ordinary order at $[1 : 0 : \dots : 0]$ gives weights $0, 1, 2$ to $x_0, x_i, z$; symmetry yields $S_X = 1$ and $A_X = n = r$. Here $D(D - 1) = 0$ and the gap $w_{\max} < d S_X$ is absent.
  \item \emph{Ground field.} Theorem~\ref{thm:main} holds over any algebraically closed field $k$ of characteristic zero: fixing an embedding into $\CC$ of a finitely generated field of definition $K_0 \subset k$ of $F$, any prime divisor $E$ over $X$ descends to a larger finitely generated subfield $K_1 \subset k$ and embeds into $\CC$ preserving $A_X(E)/S_{H_X}(E) \ge \delta_{\OO(1)}(X_{\CC}) > n + 2 - d$; taking the infimum yields $\delta_{\OO(1)}(X_k) > n + 2 - d$.
  \item \emph{Higher codimension.} Although Theorems~\ref{thm:det-finite}--\ref{thm:det-asymp} and Lemma~\ref{lem:taylor-filt} hold for arbitrary ambient spaces and filtrations, both the single relation in~\eqref{eq:gr-Tk} and the principal kernel in~\eqref{eq:Ga-embed} are used essentially here; we draw no conclusion for complete intersections of higher codimension.
\end{enumerate}
\end{remark}



\begin{thebibliography}{LXZ22}

\bibitem[AZ22]{AZ22}
H.~Abban and Z.~Zhuang, \emph{K-stability of Fano varieties via admissible flags}, Forum Math.\ Pi \textbf{10} (2022), Paper No.\ e15, 43~pp.

\bibitem[BC11]{BC11}
S.~Boucksom and H.~Chen, \emph{Okounkov bodies of filtered linear series}, Compos.\ Math.\ \textbf{147} (2011), no.~4, 1205--1229.

\bibitem[BFJ09]{BFJ09}
S.~Boucksom, C.~Favre, and M.~Jonsson, \emph{Differentiability of volumes of divisors and a problem of Teissier}, J.\ Algebraic Geom.\ \textbf{18} (2009), no.~2, 279--308.

\bibitem[BJ20]{BJ20}
H.~Blum and M.~Jonsson, \emph{Thresholds, valuations, and K-stability}, Adv.\ Math.\ \textbf{365} (2020), Paper No.\ 107062, 57~pp.

\bibitem[BLZ22]{BLZ22}
H.~Blum, Y.~Liu, and C.~Zhou, \emph{Optimal destabilization of K-unstable Fano varieties via stability thresholds}, Geom.\ Topol.\ \textbf{26} (2022), no.~6, 2507--2564.

\bibitem[CDS15]{CDS15}
X.~Chen, S.~Donaldson, and S.~Sun, \emph{K\"ahler--Einstein metrics on Fano manifolds. I--III}, J.\ Amer.\ Math.\ Soc.\ \textbf{28} (2015), no.~1, 183--278.

\bibitem[FO18]{FO18}
K.~Fujita and Y.~Odaka, \emph{On the K-stability of Fano varieties and anticanonical divisors}, Tohoku Math.\ J.\ (2) \textbf{70} (2018), no.~4, 511--521.

\bibitem[Fuj19]{Fuj19}
K.~Fujita, \emph{K-stability of Fano manifolds with not small alpha invariants}, J.\ Inst.\ Math.\ Jussieu \textbf{18} (2019), no.~3, 519--530.

\bibitem[Kaw07]{Kaw07}
M.~Kawakita, \emph{Inversion of adjunction on log canonicity}, Invent.\ Math.\ \textbf{167} (2007), no.~1, 129--133.

\bibitem[Liu22]{Liu22}
Y.~Liu, \emph{K-stability of cubic fourfolds}, J.\ Reine Angew.\ Math.\ \textbf{786} (2022), 55--77.

\bibitem[LM09]{LM09}
R.~Lazarsfeld and M.~Musta\c{t}\u{a}, \emph{Convex bodies associated to linear series}, Ann.\ Sci.\ \'Ec.\ Norm.\ Sup\'er.\ (4) \textbf{42} (2009), no.~5, 783--835.

\bibitem[LX26]{LX26}
K.~Liu and H.~Xu, \emph{K\"ahler--Einstein metrics on quartic hypersurfaces}, arXiv:2611.38927.

\bibitem[LXZ22]{LXZ22}
Y.~Liu, C.~Xu, and Z.~Zhuang, \emph{Finite generation for valuations computing stability thresholds and applications to K-stability}, Ann.\ of Math.\ (2) \textbf{196} (2022), no.~2, 507--566.

\bibitem[Mur25]{Mur25}
T.~Murayama, \emph{Relative vanishing theorems for $\mathbb{Q}$-schemes}, Algebr.\ Geom.\ \textbf{12} (2025), no.~1, 84--144.

\bibitem[PW26]{PW26}
L.~Pan and H.~Wu, \emph{K-stability and GIT for cubic hypersurfaces}, arXiv:2611.38756.

\bibitem[Tia15]{Tia15}
G.~Tian, \emph{K-stability and K\"ahler--Einstein metrics}, Comm.\ Pure Appl.\ Math.\ \textbf{68} (2015), no.~7, 1085--1156.

\bibitem[XZ26]{XZ26}
C.~Xu and Z.~Zhuang, \emph{Open problems in K-stability of Fano varieties}, arXiv:2601.15576.

\end{thebibliography}
\end{document}